\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.12in,vmargin=1.05in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,65,106}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The truncated Vojta inequality over function fields},pdfauthor={Xuyang Peng}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbf P}

\newcommand{\CC}{\mathbf C}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\FF}{\mathbf F}
\newcommand{\eps}{\varepsilon}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\red}{\mathrm{red}}
\newcommand{\logcot}[2]{\Omega^1_{#1}(\log #2)}
\newcommand{\pos}[1]{\bigl(#1\bigr)_+}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\length}{length}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\oai}[1]{\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1-December-11-2026}{OpenAI Math Release}}
\title{The truncated Vojta inequality over function fields}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a geometric proof of Vojta's conjecture with truncated counting
for points of bounded degree over characteristic-zero function fields. The target and its
boundary may vary over the base. The estimate extends to cotangent
subspaces defined over extensions of unrestricted degree.
For maps from bounded-degree covers of curves $B$ we bound the
degree of each logarithmic cotangent subbundle by the length of its
image in a cyclic torsion sheaf, up to a small ample error and a fixed
multiple of $\max\{0,2g(B)-2\}$, uniformly in $B$. For curves of bounded
gonality this gives the log canonical degree bound with coefficient one
on the log Euler characteristic, with the zeros of the differential
subtracted and no additive constant. The proof uses two filtrations on
ordinary Witt jets to count a simultaneous contact with several branches
once. We pass to covers by comparing logarithmic differentials on the
space of conjugates. We treat polarized bases of arbitrary dimension, singular pairs and
ideal sheaves.
We explain separately how the fixed-base scalar inequality follows by
specialization from OpenAI's relative number field theorem.
\end{abstract}

\section{Introduction}

Let $K=k(B)$ be the function field of a smooth projective geometrically
integral curve over a field $k$ of characteristic zero. A point $x$ over
a finite extension of $K$ determines a curve over $B$. Its ramification
over $B$ and its contacts with a divisor on the target are measured on
the same curve. The truncated inequality asks that each contact be
charged only once, including at a crossing, and that the coefficient
of the different be one in every dimension.

\begin{theorem}\label{thm:vojta}
Let $X$ be a smooth complete integral variety over $K$, $D$ a reduced
normal crossings divisor on $X$, possibly empty, and $A$ a big line
bundle. Fix $r\ge1$ and $\eps>0$. There are a proper closed set
$Z\subset X$ containing $D$ and a constant $c$ such that
\begin{equation}\label{eq:vojta}
 h_{K_X+D}(x)\le d_K(x)+N^{(1)}_{K,S}(D,x)+\eps h_A(x)+c+\deg S
\end{equation}
for every $x\in X(\overline K)\setminus Z$ of degree at most $r$ and
every finite set $S$ of places of $K$.
\end{theorem}

Write $\pi:C\to B$ for the normalization in $K(x)$, $d=\deg\pi$, and
$R_\pi$ for its ramification divisor. Our conventions are
\[
 d_K(x)=\frac{\deg R_\pi}{d},\qquad
 N^{(1)}_{K,S}(D,x)=
 \frac1d\sum_{\substack{Q\in C,\ \pi(Q)\notin S\\x(Q)\in\overline D}}
 [k(Q):k].
\]
Here $x$ extends to a map on $C$ into a fixed proper model and
$\overline D$ denotes the closure. Heights are degrees on $C$ divided
by $d$. We use additive notation for line bundles, in particular for
the canonical class $K_X$. We give the model comparisons in
\cref{sec:fields}. The set $S$ can vary since the total normalized
weight above a place $v$ is at most $[k(v):k]$.

This proves the function field case of Vojta's conjecture
\cite[Conjecture 2.3]{Vojta}, with the global fields of his \S1.
Both the residue field of the point and the points of ramification
may vary. In \cref{sec:fields} we prove the assertion also for the
divisorial heights attached to a polarization of a higher-dimensional
base. At good places away from the boundary we can subtract the length
of the relative differentials of the normalization over the chosen model.

\subsection{The geometric statement}

Until stated otherwise the ground field is algebraically closed of
characteristic zero. Fix a smooth integral projective variety $Y$, a
reduced simple normal crossings divisor $E$, and an ample line bundle
$H$. Consider a diagram of smooth projective integral curves and a map
\[
             B \xleftarrow{\ \pi\ } C \xrightarrow{\ x\ } Y
\]
with $\pi$ finite and $x(C)\not\subset E$. Put
$T=(x^*E)_{\red}$, $h=\deg x^*H$, and $\cV_x=x^*\logcot{Y}{E}$.
There is a natural map to a torsion sheaf
\begin{equation}\label{eq:theta}
 \theta_{x/\pi}:\cV_x\xrightarrow{\,dx\,}\Omega^1_C(T)
       \longrightarrow \Omega^1_C(T)/d\pi(\pi^*\Omega^1_B).
\end{equation}
At a point of index $e_Q$ the last sheaf is cyclic of length
$e_Q-1+\mathbf 1_{Q\in T}$. For $\pi$ the identity the map records
exactly one residue, the sum of the branch residues weighted by the
respective contact orders.

\begin{theorem}[Cotangent inequality]\label{thm:cot}
For $r\ge1$ and $\eps>0$ there are a proper closed subset $Z\subset Y$
containing $E$ and $c>0$ such that, whenever $\deg\pi\le r$ and
$x(C)\not\subset Z$, every coherent subsheaf $U\subset\cV_x$ satisfies
\begin{equation}\label{eq:cot}
 \deg U\le \length\theta_{x/\pi}(U)+\eps h+c\,\pos{2g(B)-2}.
\end{equation}
Here $a_+=\max(a,0)$ and the same $Z,c$ work for all the curves, maps
and subsheaves. More generally, for any finite cover
$\gamma:C'\to C$ of smooth projective integral curves and
$U\subset\gamma^*\cV_x$,
\begin{equation}\label{eq:stable}
 \frac{\deg U-\length\im\bigl((\gamma^*\theta_{x/\pi})|_U\bigr)}{\deg\gamma}
      \le \eps h+c\,\pos{2g(B)-2}.
\end{equation}
There is no bound on $\deg\gamma$.
\end{theorem}

The length in \eqref{eq:cot} is the length of the image. For example,
if $dx(U)$ is nonzero and equals $\Omega_C^1(T)(-L_U)$ for an effective
divisor $L_U$, this length is
\[
 \sum_Q\max\{0,\ord_Q(R_\pi+T)-\ord_Q L_U\}.
\]
There is a second estimate from the kernel of $dx$. Applying
\eqref{eq:cot} to $U\cap\ker dx$ gives
\begin{equation}\label{eq:ker}
 \deg U\le 2g(C)-2+\deg T-\deg L_U+\eps h+c\,\pos{2g(B)-2}.
\end{equation}
The estimates \eqref{eq:cot} and \eqref{eq:ker} use the same exceptional set. In particular the
entire conormal bundle, together with every subbundle of it, has degree
at most the error term.

\begin{corollary}\label[corollary]{cor:geo}
With the data of \cref{thm:cot},
\begin{equation}\label{eq:geo}
 \deg x^*(K_Y+E)\le \deg R_\pi+\#x^{-1}E+\eps h+c\,\pos{2g(B)-2}.
\end{equation}
If $x$ is nonconstant and $C$ has gonality at most $r$, then
\begin{equation}\label{eq:gon}
 \deg x^*(K_Y+E)+\deg L_x\le 2g(C)-2+\#x^{-1}E+\eps h ,
\end{equation}
where $L_x$ is the zero divisor of the logarithmic differential as a
map to $\Omega_C^1(T)$. It consists of the zeros of the ordinary
differential off $T$, with multiplicity.
\end{corollary}
\begin{proof}
Use $U=\cV_x$ in \eqref{eq:cot} and \eqref{eq:ker}, respectively,
taking $B=\PP^1$ in the second case. At a contact a local equation
pulls back to $u^a v$ with $u$ a parameter, $a>0$ and $v$ a unit.
The coefficient of $du/u$ in its logarithmic derivative has value $a$
at the contact.
\end{proof}

Suppose $K_Y+E$ is big. For any $\delta>0$, after enlarging $Z$ one has
\begin{equation}\label{eq:big}
 \deg x^*(K_Y+E)\le
 (1+\delta)\bigl(2g(C)-2+\#x^{-1}E-\deg L_x\bigr)
\end{equation}
for the nonconstant maps in \eqref{eq:gon}. Indeed choose $b$ with
$b(K_Y+E)-H$ effective up to linear equivalence, exclude its support,
and take $b\eps\le\delta/(1+\delta)$. In particular this gives the
bounded-gonality canonical degree estimate discussed by Autissier,
Chambert-Loir and Gasbarri \cite{ACG}. Their examples in each dimension
$n\ge2$ have ample canonical bundle and a Zariski dense union of images
with canonical degree $n(2g(C)-2)$ and genera tending to infinity.
Thus the restriction on the curves in \eqref{eq:big} matters even
for empty boundary.

\subsection{Related work and strategy}

For curve targets the strong function field $abc$ theorem of McQuillan
and Yamanoi allows covers of unrestricted degree. See Gasbarri
\cite[\S3]{Gasbarri} for the surface formulation. For constant pairs
with a faithful action of a semiabelian variety of dimension
$\dim Y-1$, Vojta
\cite[Theorem 4.2]{VojtaSplit} gives a bound without an ample error.
Guo, Nguyen, Sun and Wang \cite[Theorem 1]{GNSW} treat integral points
of tori with an additional divisor. For surfaces, Capuano and Turchet
\cite{CT} study the nonsplit Lang--Vojta problem for ramified covers
of the two-dimensional torus. Garcia-Fritz \cite{GF} gives explicit
exceptional sets for truncation estimates with sufficiently many
ample curves integral for a symmetric differential, summing the
counts over the components. Gao \cite{Gao} proves the
inequalities for gcd heights and truncated counting on abelian
varieties over complex curve function fields for rational points,
allowing an arbitrary reduced divisor in the latter estimate.
For constant complex targets of maximal Albanese dimension,
Yamanoi \cite[Corollary 2]{Yamanoi} bounds the log canonical degree
by the truncated count, an ample error and a target-dependent
multiple of the genus for arbitrary curves
and reduced boundary. For very general divisors of degree
$e>(3n+3)/2$ in the families on $\PP^n\times B$ of Abe \cite{Abe},
his estimate controls the hyperplane degree with an explicit
exceptional locus and no bound on the covering degree. For bounded
degree, \eqref{eq:vojta} gives the log canonical coefficient $e-n-1$
on the hyperplane height before the ample error.

Our proof uses the Witt vector methods of the two OpenAI preprints
\cite{ABC,BL}. Theorem A of \cite{BL} concerns number fields.
In particular \cite[Theorems 11.2 and 11.5]{BL} already bound
cotangent determinants in every rank over arbitrary extensions of a
point field, using local image lengths of an Euler pairing. Our
function field counterpart uses the differential of a map of varieties
and descent of a subspace of maximal degree.
OpenAI's relative theorem \cite{Relative} also has a consequence
by specialization. Its exceptional set is independent of the base
number field. As we show in \cref{sec:spec}, this yields
\cref{thm:vojta} and supplies an alternative input for the
cotangent argument on bases of bounded gonality. Our direct proof gives a single
exceptional set and a linear genus error as $B$ varies even through
curves of unbounded gonality.
The geometric theorem of \cite[Theorem 14.1]{BL} bounds a positive multiple
of an ample degree by the log Euler characteristic on the geometric
open of a log general type pair, for curves of arbitrary gonality.
Here we seek the full class $K_Y+E$ for arbitrary pairs. We give the
Witt arguments needed for this purpose, including the projection
estimate of \cite[\S3]{ABC}. The construction of the canonical twist,
the passage to varying constants and the use of foliations follow
\cite[\S\S8--10, 12--14]{BL}.

There are two coefficient problems. First, at a crossing of orders
$n_1,\ldots,n_s$ we need vanishing proportional to
$\sum n_i-1$. Treating the branches separately loses one for each
branch. We impose two sets of linear conditions on \emph{ordinary}
Witt jets. The first excludes small normal weights after adding the
order of the coefficient. On a projective model of a chart with one
common power parameter, failure of the desired divisibility then
forces a large weight in a single row. A second filtration bounds the
cost of removing those terms. Both costs are small by concentration.
The common parameter, the omission of one variable and the two
counts of atypical monomials already occur for scalar polynomials in
\cite[Lemma 6.2]{BL}. There an ordinary bound on total weighted degree
controls the number of base monomials. On a general variety we instead
estimate the two filtrations by their symbols on projective divisors,
with a bound independent of the ratio of energy to canonical twist.

A closely related filtration appears in Wu and Peng
\cite[\S\S4--5]{WP}. They use logarithmic Witt coordinates, one
parameter for simultaneous contacts, and a filtration on intersections
of boundary components. Their rank count for tangential symbols and
upper-tail estimate give a positive ample slope for big orbifold
pairs. Here both filtrations are on ordinary jets at divisors,
first on the target and then on projective models of the power charts.
Their combination produces prescribed ordinary vanishing while
retaining the full canonical twist, without a bigness hypothesis on
$K_Y+E$.

Second, the jet estimate has a large coefficient on the genus. We use
it only on $B$. After a slope argument, we test varying subspaces by
the actual residue functional of a curve. This bounds all subsheaves
of the kernel in \eqref{eq:theta} on $B$. A label in a symmetric power
then gives an injection of kernels on $C$ into a pulled-back bundle
from $B$. The chain rule preserves the full integral condition on a
differential, which accounts for the image length in \eqref{eq:cot}.
The degree bound on $\pi$ enters through the symmetric power.

\clearpage
\tableofcontents

\section{Ordinary Witt jets and the canonical twist}\label{sec:jets}

Our first goal is an estimate for $y:B\to Y$ under a finite test on
its image. For very ample $H$ and any $\eta>0$, it will have the form
\begin{equation}\label{eq:test}
 \deg y^*(K_Y+E)\le \# y^{-1}E+\eta\deg y^*H+c\,\pos{2g(B)-2}.
\end{equation}
We first construct sections with a twist close to $-K_Y$. We then
obtain the contribution of $E$ by vanishing and prove that a suitable
derivative survives restriction to the curve.

\subsection{Coordinates and symbols}

Work over $\kappa=\overline{\FF}_p$. Put $W=W_{m+1}$ for the
$p$-typical Witt vectors of length $m+1$, with $m\ge1$, and $P=p^m$.
The coordinates, called slots, are numbered from $0$ to $m$. In a
monomial a slot of level $j$ has weight $p^j$ and energy $jp^j$, both
extended additively. Write $[a]=(a,0,\ldots,0)$ and let $I_j$ be the
ideal of vectors zero below level $j$.

We recall the elementary facts used below. The ghost polynomials
$\sum_{i\le j}p^i X_i^{p^{j-i}}$ defining the Witt laws give
homogeneity of weight $p^j$ for the addition law at level $j$ and
bihomogeneity of weights $(p^j,p^j)$ for multiplication. Multiplication
by $[a]$ scales slot $j$ by $a^{p^j}$. In characteristic $p$ the product
of the pure slots $V^i[a]$ and $V^j[b]$ is
$V^{i+j}[a^{p^j}b^{p^i}]$, interpreted as zero past level $m$.
One may check the identity over the perfect closure of the field of
indeterminates, where $V=pF^{-1}$ for Witt Frobenius $F$.
Each vector is the Witt sum of its pure slots. In particular
$I_i I_j\subset I_{i+j}$, and $I_{m+1}=0$.

For a smooth lift $\cY/W(\kappa)$ of $Y/\kappa$ consider the functor
$R\mapsto\cY(W(R))$ on $\kappa$-algebras. In lifted \'etale coordinates
it is represented by the base chart with the positive slots of the
coordinates freely adjoined. Indeed the given base point selects the
sheet, and lifting through $I_1$ is unique for an \'etale morphism.
Let $\cJ_t(Y)$ be the sheaf of fibre polynomials of energy at most $t$.
We suppress the lift from the notation.

\begin{lemma}\label[lemma]{lem:symbol}
Pullback by morphisms of lifts preserves the energy bound. The sheaf
$\cJ_t(Y)$ is a vector bundle with a filtration whose successive factors
are
\begin{equation}\label{eq:symb}
 \bigotimes_{j=1}^m(F_Y^j)^*\Sym^{u_j}\Omega_Y^1,
 \qquad \sum_j jp^ju_j\le t ,
\end{equation}
where $F_Y$ is absolute Frobenius.
\end{lemma}
\begin{proof}
For addition use homogeneity and the fact that levels at most $j$
occur in slot $j$. For multiplication expand in pure slots. The
energy in the product of two pure slots at levels $i,j$ is
$i p^i p^j+j p^j p^i=(i+j)p^{i+j}$. Addition of these products
preserves the bound. In an \'etale chart, start at the jet with all
positive coordinate slots zero. Evaluation of a regular function is
given by its formal expansion there in coordinate changes in $I_1$.
This expansion terminates and its coefficients are Witt vectors
depending only on the base. This proves functoriality.

Order multidegrees in the positive slots lexicographically, starting
with level $m$. At level $j$ a coordinate change is linear in the
level-$j$ slots plus terms in lower levels. Its linear part is the
ordinary Jacobian raised entrywise to $p^j$. Indeed $I_j/I_{j+1}$ for
$j>0$ is square-zero and a Witt vector acts on it by the $p^j$-th power
of its base. This triangular transition gives \eqref{eq:symb}, as
in \cite[\S12]{BL}.
\end{proof}

On a smooth projective curve $B$, a nonzero section of
$\cJ_t(B)\otimes M$ vanishing coefficientwise along an effective
divisor $Q$ therefore satisfies
\begin{equation}\label{eq:curve}
       \deg Q\le\deg M+t\,\pos{2g(B)-2}.
\end{equation}
Indeed take its first nonzero symbol after twisting by $-Q$. The
exponent of $\Omega^1_B$ in that line bundle is $\sum_j p^ju_j\le t$.

\subsection{The weighted simplex}

From now on $n=\dim Y>0$. For an integer $q\ge1$ let
$L=H-qK_Y$. Set
\[
 s_m=\sum_{j=1}^m\frac1j,\qquad
 \Lambda=\frac{nm+1}{s_m},\qquad
 D_* = A P,\qquad t=\Lambda D_*,\qquad \lambda=D_*/q,
\]
where the positive integer $A$ will be sufficiently divisible to make
all indicated parameters integral. In this construction $A$ is a
number. The array of exponents $\mathbf a=(a_{ij})$, $1\le i\le n$,
$1\le j\le m$, ranges over
\[
 \cI=\left\{\mathbf a\in\ZZ_{\ge0}^{n\times m}:
             \sum_{i,j} jp^j a_{ij}\le t\right\}.
 \qquad
 N=|\cI|,\quad w_i=\sum_j p^j a_{ij},\quad w=\sum_i w_i .
\]
Here $w_i$ measures the total weight in coordinate $i$. The following
form of concentration from \cite[\S13]{BL} will handle both tails of
the distribution.

\begin{lemma}\label[lemma]{lem:tail}
For each fixed integer $b\ge1$ and $\delta>0$ the uniform means on
$\cI$ of
\[
 \left|w_i/D_*-1\right|^b,\qquad
 (1+w/D_*)^b\,\mathbf 1_{\{|w_i/D_*-1|\ge\delta\}}
\]
tend to zero as $m$ tends to infinity after taking a limsup in $A$,
uniformly in $p$.
\end{lemma}
\begin{proof}
For fixed $m$ put $z_{ij}=jp^ja_{ij}/D_*$. The mesh in each direction
is at most $m/A$. The equal-volume boxes with these lower corners
cover the positive simplex $\sum z_{ij}\le\Lambda$ and are contained
in the simplex with upper bound $\Lambda+nm^2/A$. Hence averages of
continuous functions converge uniformly in $p$ to the simplex means.

For the uniform distribution on this simplex write
$z_{ij}=\Lambda e_{ij}/S$, where the $e_{ij}$ and one further slack
variable are independent mean-one exponentials and $S$ is their sum.
This follows by changing to the sum and the proportions. Then
\[
 \sum_j z_{ij}/j=\frac{nm+1}{S}
 \left(1+\frac{1}{s_m}\sum_j\frac{e_{ij}-1}{j}\right).
\]
The centered sum has bounded exponential moments at $\pm1/2$, since
the logarithms of the individual moments are $O(j^{-2})$. The gamma
integral gives $\mathbb E S^{-a}=(nm-a)!/(nm)!$ for integers
$0\le a\le nm$. Thus both factors tend to one in every fixed finite
moment norm. This proves the first assertion. Cauchy--Schwarz and the
first assertion with higher moments give the second on the grid.
\end{proof}

\subsection{A uniform supply of sections}

We work with reductions of geometric data fixed in characteristic
zero. A finite list of smooth varieties, morphisms, charts, line
bundles and divisor identities is spread over a finitely generated
integral $\ZZ$-algebra, localized as needed. We keep the smoothness,
geometric integrality, projectivity, \'etaleness and normal crossings
conditions used on the fibres. The lifts are obtained from
$W(\kappa)$-points of the spread. We will specify the complete list of
auxiliary varieties before choosing $m$.

\begin{proposition}\label[proposition]{prop:supply}
For a fixed smooth projective $Y$, very ample $H$ and fixed $q$ there
is $c_0>0$ such that
\begin{equation}\label{eq:supply}
       h^0(Y,\cJ_t(Y)\otimes L^\lambda)\ge c_0 N D_*^n
\end{equation}
on the reductions, for all sufficiently large $m$, then sufficiently
large divisible $A$, then sufficiently large $p$.
\end{proposition}
\begin{proof}
We include the canonical twist argument of \cite[\S13]{BL} to track
the size of the space available for vanishing conditions.
Take a full flag of the cotangent space at the generic point in
characteristic zero. Resolving its graph in the flag bundle gives a
smooth projective modification $\rho:Y'\to Y$ on which
$\rho^*\Omega_Y^1$ has a flag of subbundles. Its line factors $L_i$
sum to $\rho^*K_Y$. By bigness write
$a\rho^*H=H'+U$ with $H'$ very ample and $U$ effective.
Spread these choices, retaining an isomorphism open, and take
$a\mid\lambda$. Pull the bundle in \eqref{eq:supply} back and twist
by $-(\lambda/a)U$. Sections of this new bundle inject into those in
\eqref{eq:supply} by normality and the projection formula.

The monomial filtration from the flag refines \eqref{eq:symb} after
pullback. Its line factors after twisting are
\[
 Q_{\mathbf a}=(\lambda/a)H'+\sum_i(w_i-D_*)L_i,\qquad
 \mathbf a\in\cI.
\]
Indeed absolute Frobenius multiplies line classes by $p$. Put
$z=\sum_i|w_i-D_*|$. Uniformly on the spread,
\begin{equation}\label{eq:hilb}
 h^0(Q_{\mathbf a})-h^1(Q_{\mathbf a})
 \ge \frac{(H')^n}{n!}(\lambda/a)^n
       -O\bigl(D_*^{n-1}+z(1+D_*+z)^{n-1}\bigr).
\end{equation}
At $z=0$ use the Hilbert polynomial and relative Serre vanishing.
Express each $L_i$ as a difference of fixed very ample classes.
Changing the twist one such class at a time changes $h^0$ and $h^1$
by at most the sum of the relevant cohomology dimensions on a
hyperplane section, by the restriction sequence. In dimension $b$
on successive proper sections these dimensions for twists of total
absolute coefficient at most $l$ are $O((1+l)^b)$. Indeed start in
dimension zero and telescope to the untwisted sheaf, using the bound
in dimension $b-1$ at each step. One can choose the sections for
this induction from a finite tree of depth $n$ in characteristic
zero. Their untwisted cohomology is uniformly bounded after spreading.
This proves \eqref{eq:hilb}.

For an extension, $h^0-h^1$ is at least the sum of the two corresponding
differences, by the long exact sequence. Sum \eqref{eq:hilb} and use
\cref{lem:tail} up to moment $n$. The average error divided by
$D_*^n$ becomes arbitrarily small, while the leading coefficient
is fixed and positive.
\end{proof}

\section{Vanishing at a simultaneous contact}\label{sec:cuts}

Consider first two local boundary equations. Along a curve on which
they have orders $2$ and $3$, we will require vanishing close to
$4D_*$ after writing them as $G^2Y_1,G^3Y_2$. Each contributes its
full order to a filtration involving the positive slots of $G$.
Passing from this filtration to ordinary vanishing costs about $D_*$
for the single coordinate $G$. This section makes the argument
uniform over a finite collection of such substitutions.

\subsection{Two filtrations at a smooth divisor}

Let $F$ be a smooth prime divisor on a smooth projective $n$-fold
with the same lifting conventions as above. Choose adapted \'etale
coordinates on a lift, with $z=0$ defining the lifted $F$. In a
regular frame of a line twist $M$ define the normal order $\nu$ of a
jet polynomial to be the minimum over its nonzero terms of
\begin{equation}\label{eq:nu}
      \ord_F(\text{coefficient})+w_1,\qquad
      w_1=\sum_{j>0}p^j a_{1j},
\end{equation}
using row one for $z$. Set $\nu(0)=\infty$. The condition $\nu\ge l$
is intrinsic. Indeed another equation is $z'=uz$ with $u$ a unit
on the lift. Bihomogeneity gives every term of $z'_j$ normal order
at least $p^j$, and the other coordinates are regular. Apply also the
inverse change. Locally the coefficient of $\mathbf a$ must be
divisible by $z_0^{\max(0,l-w_1)}$, a condition valid on the whole
chart since $F$ is Cartier and the chart is regular.

\begin{lemma}\label[lemma]{lem:cost}
Let $M=L_0^\lambda$ for a fixed line bundle $L_0$. For
$\mathcal S\subset\cI$ put $B(\mathcal S)=
\sum_{\mathbf a\in\mathcal S}(D_*+w)^{n-1}$. Let $l,b$ be nonnegative
integers bounded by a fixed multiple of $D_*$. In the space of global
sections of $\cJ_t\otimes M$ the following codimension bounds hold.
\begin{enumerate}
\item Imposing $\nu\ge l$ costs at most
$C D_* B(\{w_1<l\})$.
\item In a space already satisfying $\nu\ge l$, imposing coefficientwise
vanishing of order $b$ along $F$ costs at most
$C D_* B(\{w_1>l-b\})$.
\end{enumerate}
The constant is independent of $m,A,p$. The bounds apply also to the
inverse images of these conditions under linear maps into the stated
spaces.
\end{lemma}
\begin{proof}
Write $N_F^*=\OO_F(-F)$ and $v_j=\sum_{i>1}a_{ij}$.
In the layer $\nu=d$ a term with the specified normal exponents
has ordinary base order $d-w_1\ge0$. Filter the layer first by the
multidegrees of \eqref{eq:symb} and then by the normal exponents.
The resulting factors on $F$ are
\begin{equation}\label{eq:factors}
 M|_F\otimes (N_F^*)^d\otimes
       \bigotimes_j(F_F^j)^*\Sym^{v_j}\Omega_F^1,\qquad w_1\le d,
\end{equation}
where $F_F$ denotes absolute Frobenius on $F$.
To check the second filtration, in a fixed multidegree use the
linear Jacobian terms. Changing a tangential slot to a normal one
raises $\nu$ and hence disappears in the layer. Changing a normal
slot to a tangential one carries $z_0^{p^j}$ and decreases the normal
exponent. Thus the smaller normal exponents come first. The normal
diagonal contributes $(u|_F)^{p^j}$ per level-$j$ slot, adding
$w_1$ to the conormal exponent $d-w_1$ of the coefficient.
Lower-level terms were already accounted for by the first filtration.

For ordinary base order $d<b$ take the leading coefficient along
$F$ after imposing order at least $d$. The condition $\nu\ge l$
restricts it to $w_1\ge l-d$. This subspace is invariant since setting
$z_0=0$ in a coordinate substitution cannot decrease normal weight.
In a fixed multidegree a normal slot now changes only diagonally,
while a tangential slot can acquire a normal part. Take the larger
normal exponents first. The factors are \eqref{eq:factors} with
conormal exponent $d+w_1$ in place of $d$.

Each factor has at most its rank times $C(D_*+w)^{n-1}$ sections.
Indeed choose generically independent sections of the tangent bundle
of $F$ twisted by a fixed sufficiently ample line. This embeds
$\Omega_F^1$ in a sum of $\dim F$ copies of that line, isomorphically
at the generic point. Symmetric powers, Frobenius pullbacks and tensor
products of the maps are still injective by generic injectivity and
local freeness of the source. The line twists are bounded above by
$O(D_*+w)$ times a fixed ample class using effective differences.
Apply the Hilbert polynomial. These comparisons all spread from
characteristic zero. For $\dim F=0$ the bound holds directly.

As in the face estimate of \cite[\S4.4]{WP}, the rank counts
precisely the distributions of the $v_j$ among the
tangential rows. Taking global sections therefore counts each array
at most once per layer. Sum over $0\le d<l$ in the first case and
$0\le d<b$ in the second. Only the dimension of the image on each
layer is needed, which also proves the assertion about linear maps.
\end{proof}

\subsection{One parameter for all the branches}

Fix a finite cover of $Y$ by Zariski opens $U$ with \'etale coordinates
$z_1,\ldots,z_n$ in which $E$ has equation $z_1\cdots z_s=0$.
Let $M_0$ be a positive integer and $0<\delta<1/4$.
For each nonzero vector $(e_1,\ldots,e_s)\in\{0,\ldots,2M_0\}^s$
write $e=\sum_i e_i$. We use the substitution
\begin{equation}\label{eq:power}
         z_i=G^{e_i}Y_i\quad(i\le s),\qquad z_i=Y_i\quad(i>s)
\end{equation}
with Witt operations. The base point on $U$ is included in this
notation. Thus the ring of substitution is the ring on the base
fibre product with $U$ over affine $z$-space, with the positive input
slots freely adjoined.

\begin{proposition}\label[proposition]{prop:common}
For $m,A,p$ sufficiently large in the order of \cref{prop:supply},
there is a nonzero section $\sigma$ as in \eqref{eq:supply} whose
value after every substitution \eqref{eq:power} in a regular frame
is divisible by
\begin{equation}\label{eq:b}
          G_0^{b_e},\qquad b_e=\max\{0,\lfloor(e-1-\delta)D_*\rfloor\}.
\end{equation}
This divisibility holds in the ring of substitution, hence also
after evaluation in rings with nilpotents.
\end{proposition}
\begin{proof}
For each pattern choose $j$ with $e_j>0$. First set $Y_j=1$.
The resulting fibre product is \'etale over the affine $n$-space
of $G,Y_{i\ne j}$, and $G=0$ is smooth there. In characteristic
zero take a projective compactification of each component, close
the graph of its map to $Y$ and resolve the pair with the closure
of $G=0$, preserving the given smooth open pair. This gives smooth
projective $n$-folds $V$, morphisms $\rho:V\to Y$ and smooth strict
transforms $F$ of the components of $G=0$. We use only the varieties $V$
meeting that divisor. All these data, including the chart formulas
for the morphisms, go into the spread before $m$ is chosen.

Choose $\tau>0$ with $2nM_0\tau<\delta/3$ and put
$l_0=\lceil(1-\tau)D_*\rceil$. On $Y$ impose normal order at least
$l_0$ along each component of $E$. By the first bound of
\cref{lem:cost} and \cref{lem:tail} the total cost divided by
$ND_*^n$ tends to zero in the indicated order of parameters. On a
chart the coefficient of each monomial is then divisible by
\[
                 \prod_{i\le s} z_{i0}^{\max(0,l_0-w_i)}.
\]
The parameters define distinct primes where they vanish. Under
\eqref{eq:power}, slot $a$ of $z_i$ has normal order in $G$ at least
$e_i p^a$ by bihomogeneity. Thus the jet pullback to $V$ satisfies
\[
                      \nu_F(\rho^*\sigma)\ge e l_0 .
\]
This is checked at the generic point and holds along the whole
divisor by coefficient divisibility. Its twist is
$(\rho^*L)^\lambda$ and its energy is at most $t$.

Now impose ordinary vanishing to order $b_e$ on these pullbacks.
Whenever $b_e>0$ we have $e l_0-b_e\ge (1+2\delta/3)D_*$.
The second bound of \cref{lem:cost} now uses the upper tail of the
row weight. The list of projective varieties and divisors is fixed,
so the total cost is again $o(ND_*^n)$. In particular the constants
in both bounds are independent of the growing ratio $t/D_*$.
By \cref{prop:supply} a nonzero section remains.

Finally restore $Y_j$. On $Y_{j0}\ne0$, extract an $e_j$-th root of
this base unit by a faithfully flat \'etale extension. For $p>2M_0$
it lifts through $I_1$ to an $e_j$-th root $v$ of the Witt unit
$Y_j$. Replacing $G$ by $Gv$ and the boundary inputs $Y_i$ by
$v^{-e_i}Y_i$ sets $Y_j$ to one, preserves the target jet and
multiplies $G_0$ by a unit. Divisibility descends to the localization.
The full chart is flat over the polynomial ring in the base inputs
by \'etaleness and free adjunction of positive slots. Consequently
$Y_{j0}$ is a nonzerodivisor modulo each positive power of $G_0$.
This removes the localization.
\end{proof}

\section{A derivative that survives restriction}\label{sec:proj}

A section supplied by \cref{prop:common} might vanish on all jets of
the curve. We adapt the projection and translation argument of
\cite[Lemmas 14.3 and 14.4]{BL} to ordinary jets with the divisibility
of \cref{prop:common}. We differentiate in the ambient variety.
We need a uniform
bound on the degree of the locus over which all derivatives of small
weight can vanish, and a separate bound on what differentiation costs
at the contacts.

\subsection{Projection of high index}

For a scalar polynomial $f$ on $W^b$, define its index at $x$ to be
the least weight of a nonzero monomial in $f(x+\Delta)$, using Witt
addition. The index of zero is infinite. Taking a coefficient of
increment weight $a$ in $f(X+\Delta)$ lowers a weight bound by $a$
and decreases the index by at most $a$. The latter assertion follows
by translating again and using associativity and homogeneity in the
two increments.

\begin{lemma}[{\cite[Lemma 3.4]{ABC}}]\label[lemma]{lem:index}
Fix $b,m$ and positive $A_0,c$. For all sufficiently large $p$ and
every nonzero $f$ on $W^b$ of weight at most $A_0P$, the bases of
points of index at least $cP$ lie in the zero set of a nonzero
polynomial of ordinary degree bounded in terms of $b,m,A_0,c$ alone.
\end{lemma}
\begin{proof}
We recall the argument. In length one use $f$ itself. Otherwise let
$Z$ be the last slot of one vector and $d=\deg_Z f\le A_0$. Let
$\partial$ be the invariant derivation given by the linear coefficient
of an increment in the penultimate slot. It costs weight $P/p$ and
$\partial^p=\partial_Z$. For the identity, the last two slots at the
origin form an additive copy of $W_2$ by Verschiebung. In its
coordinates the derivation is $\partial_u-u^{p-1}\partial_Z$.
Its $p$-th iterate is a derivation sending $u$ to zero and $Z$ to
$-(p-1)!=1$. Earlier slots are fixed, so invariance gives the identity.

The field of rational functions in all slots except $Z$ is stable
under $\partial$ and contains $\partial Z$. Over this field
$f,\partial f,\ldots,\partial^d f$ form a basis of the polynomials of
degree at most $d$ in $Z$ for $p>d$. A first dependence would make the
smaller span stable under $\partial$, hence contain the ordinary
$Z$-derivatives through order $d$, which have distinct degrees.
The coefficient determinant in $1,Z,\ldots,Z^d$ is therefore nonzero,
independent of $Z$ and of weight at most $(d+1)A_0P$. Adding multiples
of the other columns to the constant column puts the full polynomials
in it. Expanding there gives index at least $(c-d/p)P$ at the given
points. Projection to the shorter vector preserves this index.
Repeat for each last slot. The weight multipliers are bounded by
iterating $a\mapsto (1+\lfloor a\rfloor)a$ starting from $A_0$.
Thus the weight remains $O(P)$ and the index is at least $cP/2$
for large $p$.

Raise the resulting polynomial to the power $\lceil 2(b+1)/c\rceil$,
giving $Q$ of index at least $(b+1)P$. In the shortened slots $U$
write $Q=\sum_I U^I Q_I^p$ with each entry of $I$ less than $p$.
Reduce $Q(U+\Delta)$ modulo the $p$-th powers of all increment
variables. Then $Q_I(U+\Delta)^p=Q_I(U)^p$. The monomials
$(U+\Delta)^I$ in the translated slots form a basis of this
truncated algebra over $\kappa[U]$. Indeed ordinary subtraction of
$U$ after Witt addition gives a triangular coordinate change fixing
zero with diagonal one, preserving the truncation ideal in both
directions. Ordinary shifts of the resulting monomial basis give an
invertible triangular matrix.

Consequently each $Q_I^p$ is a polynomial combination of translated
coefficients of $Q$ of increment weights at most
$b(p-1)\sum_{j=0}^{m-1}p^j=b(P-1)$. Its index at the projected points
is at least $P$. A nonzero $Q_I$ has index at least $P/p$ there and
weight $O(P/p)$. Induction on length finishes the proof.
\end{proof}

\subsection{Translation at a finite projection}

Before choosing the jet parameters fix a finite linear projection
$h:Y\to\PP^n$ in the embedding by $H$, generically \'etale, and a
nonzero rational frame $\ell$ of $L$. The projection is flat by
smoothness and equality of dimensions. Write $R$ for its Jacobian
divisor, $T_\ell$ for the sum of the zero and pole divisors of $\ell$,
and $H_\infty=h^*(x_0=0)$. Choose a form $G'$ on $\PP^n$ of degree $a$
such that
\[
             J=h^*\operatorname{div}(G')\ge R+T_\ell+H_\infty+E.
\]
Use a power of a form containing the images of these divisors.
Spread the data, including $h$ as a morphism on the lift.

Off $J$ write $\sigma=\ell^\lambda f$ in the positive affine
projection slots. Translate the projected Witt coordinates by Witt
increments $\Delta$, continuing the given sheet over the translated
base by formal \'etaleness. Define
\[
 D_\alpha\sigma=\ell^\lambda[\Delta^\alpha] f(\text{translated jet}),
 \qquad u(\alpha)=\sum_{i=1}^n\sum_{j=0}^m p^j\alpha_{ij},
\]
where the rows are the $n$ affine coordinates and the level-zero
increments are included. The frame outside the bracket is evaluated
at the initial base. The translated base depends only on the base and
the level-zero increments, so each coefficient is regular off $J$ and
has energy at most $t$ in the original positive slots.

\begin{lemma}\label[lemma]{lem:poles}
Put $u_\alpha=u(\alpha)$ and $K_0=2M_0+m+1$.
\begin{enumerate}
\item $D_\alpha\sigma$ extends as a section of
$\cJ_t(Y)\otimes L^\lambda((m+3)u_\alpha J)$.
\item Let an integral jet over a discrete valuation ring have generic
base off $J$ and satisfy \eqref{eq:power} with $G_0\ne0$. In a
regular frame, for a local equation $j_0$ of $J$,
\begin{equation}\label{eq:translate}
 \ord\bigl(j_0^{(m+3)u_\alpha}D_\alpha\sigma\bigr)
             \ge (b_e-K_0u_\alpha)\ord G_0 .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\mathcal R$ be the discrete valuation ring over $\kappa$. Use
lifted \'etale coordinates near the centre of the jet, adapted to
$E$ for the second assertion. Write $d$ for the determinant of the
lifted Jacobian of $h$ at the Witt point, in a projective chart with
a unit coordinate at the centre. Put $u=d_0$, a local equation of
the pullback of $R$ up to a unit. Write the frame coefficient of
$\ell$ as a ratio of two regular functions cutting out its positive
and negative divisors. Denote their product at the initial base
by $v$.

We claim that scaling each Witt increment by
\begin{equation}\label{eq:scale}
                         [u]^{m+2}[v b]
\end{equation}
for $0\ne b\in\mathcal R$ makes the translated source coordinates
integral formal series, with displacement divisible in the Witt ring
by $[v b]$ and quotient zero at zero increments.
On projective space translation is the matrix adding $\Delta_i x_0$
to $x_i$ for $i>0$. In the chart through the centre its displacement
is an integral series without constant term in the Witt inputs.
The inverse series of the lifted map at the initial point has
degree-$\nu$ part with denominators dividing $d^{2\nu-1}$. Indeed the
linear part uses the adjugate. In degree $\nu$ a nonlinear term of
arity $l\ge2$ uses earlier denominators with sum of exponents
$2\nu-l$ before one more inverse Jacobian. This bound persists after
composition with the projective displacement.

Since $[u]-d\in I_1$, the binomial formula gives
$[u]^{k+m}\in d^k W(\mathcal R)$ for $k\ge1$. The inequality
$(m+2)\nu\ge 2\nu-1+m$ proves the claim by clearing denominators
term by term. More precisely, one can work modulo each power of
the ideal of the increment slots. The kernel on Witt rings of setting
the increments to zero is then nilpotent, by reduction to level zero
and nilpotence of $I_1$. Hence only finitely many terms occur.
Formal \'etaleness in the source chart and compatibility of the
truncations give the translated jet. Uniqueness over the fraction
field identifies it with the original translation there.

At level zero the two functions defining the frame change by multiples
of $v$ vanishing at zero increments. Thus their ratios to their initial
values are units of the integral series ring. Transporting the frame
back, even to the power $\lambda$, costs no further poles. With
$b=1$ the scaling costs
$u_\alpha((m+2)\ord u+\ord v)$ on extraction of the coefficient.
At a prime of $Y$ take the local discrete valuation ring, adjoin
independent positive slots and localize at its uniformizer. The
resulting valuation is the minimum of the coefficient valuations.
This proves the first assertion by normality.

For the contact take $b=G_0^{K_0}$. Again by the binomial formula
$[b]$ is divisible by $G^{e_i}$ for every $i$, since $G-[G_0]\in I_1$.
Thus every translated boundary value still factors as in
\eqref{eq:power} with the same $G$ on each formal truncation.
Apply \cref{prop:common} and the frame comparison. The extra scaling
cost is $K_0u_\alpha\ord G_0$, which gives \eqref{eq:translate}.
\end{proof}

\subsection{The exceptional degree}

\begin{lemma}\label[lemma]{lem:low}
For fixed preceding parameters, including $m,A$, there is $d_0$
independent of $p$ and of the nonzero $\sigma$ such that, off a proper
hypersurface section of degree at most $d_0$ containing $J$ in support,
at each jet some $D_\alpha\sigma$ with $u(\alpha)<P$ is nonzero.
\end{lemma}
\begin{proof}
We bound the poles of the coefficients of $f$ as a polynomial in
the positive affine projection slots $\xi$. This bound may grow
with $t$, since it is used only in the projection estimate.

At a base prime take an integral jet in a source chart and write its
projected homogeneous Witt coordinates as $(y_0,\ldots,y_n)$ with
a unit coordinate. Set $w=(y_0)_0$ and $a_i=(y_i)_0/w$. Replace this
tuple by
\[
       \big([w],\, [w](a_1,\xi_{11},\ldots,\xi_{1m}),\ldots,
                    [w](a_n,\xi_{n1},\ldots,\xi_{nm})\big).
\]
The bases are unchanged and the positive slots have factors $w^{p^j}$,
so the new entries are integral and polynomial in $\xi$. In the
chart with a unit coordinate the displacement belongs to $I_1$.
Invert the map as in \cref{lem:poles}. Truncated through level $j$,
a term of degree $\nu$ has numerator in $I_\nu$, denominator
$d^{2\nu-1}$, and vanishes for $\nu>j$. On the numerator
$([u]-d)^{j+1-\nu}$ vanishes. Thus $[u]^{2\nu-1+j-\nu}$ clears this
denominator on that term, and $[u]^{2j}$ works for all terms.
The source slot at level $j$ has pole order at most
$2jp^j\ord u$. By energy, followed by division by the frame, the
coefficients of $f$ have poles bounded by $2tR+\lambda T_\ell$.

Multiplication by $(h^*G')^{2t+\lambda}$ now gives a polynomial in
$\xi$ of weight at most $t$ with coefficients in
$h^*\OO_{\PP^n}(a(2t+\lambda))$. Take its norm along $h$, holding
$\xi$ fixed. This is the determinant of multiplication on a locally
free algebra of rank $d_h=\deg h$ in a local frame. It is nonzero
by the generic field norm. On the affine projection space the result
is a scalar polynomial in all slots of weight at most
\[
                  d_h\bigl(a(2t+\lambda)+t\bigr)=O(P).
\]
Indeed the norm line bundle accounts for the ordinary base degree.

Off $J$ the translated norm is the product of the translated factors
on the sheets, since the finite \'etale algebra splits over the
formal increment ring at a geometric base point. The factor on the
given sheet is the translated $f$ times a unit. Vanishing of all
the indicated derivatives would therefore give index at least $P$
for the norm. Use \cref{lem:index} with $c=1$, homogenize the base
equation, multiply by $G'$ and pull back by $h$. This is a proper
hypersurface section because $h$ is surjective and given by linear
forms. Its degree has the asserted uniform bound.
\end{proof}

\section{Curves on a fixed target}\label{sec:base}

\subsection{The finite test}

\begin{proposition}\label[proposition]{prop:test}
Let $H$ be very ample and $\eta>0$. There are $d_0,c$ such that
\eqref{eq:test} holds for all maps $y:B\to Y$ whose image is in no
hypersurface of degree at most $d_0$ in the given embedding unless
that hypersurface contains $Y$. We take $d_0$ large enough to
exclude images in $E$.
\end{proposition}
\begin{proof}
Dimension zero is immediate. Otherwise use the preceding construction
for $q,M_0,\delta,m,A$ to be specified below, and $d_0$ from
\cref{lem:low}. Put $h_y=\deg y^*H$ and choose constants
$C_E,C_J$ with $\deg y^*E\le C_E h_y$ and $\deg y^*J\le C_J h_y$,
using ampleness and $J\sim aH$.

Spread this particular curve and map along with all contacts, in
addition to the fixed data. After localization the parameter ring
can be taken smooth over an open of $\operatorname{Spec}\ZZ$ by
generic smoothness. The marked points give disjoint sections and the
equalities for the pullbacks of the individual boundary divisors as
sums of these sections persist. Degrees and genera are constant.
The hypersurface test persists as well. In each of finitely many
degrees take the restriction of ambient forms to $Y$ and then to
the curve. Equality of the two kernels persists by cohomology and
base change and constancy of the ranks after shrinking. There are
geometric points in arbitrarily large residue characteristics, and
smoothness permits lifting to $W(\kappa)$. In particular the contact
factorizations hold on the lift itself.

Choose $\sigma$ on the reduction. At a jet of $B$ over a point
mapping outside the hypersurface of \cref{lem:low}, a derivative
with $u(\alpha)<P$ has nonzero value on the image jet. Clearing
its poles gives a nonzero section of
\[
       \cJ_t(B)\otimes y^*(\lambda L+(m+3)u(\alpha)J).
\]
Consider a contact $Q$ with orders $n_i$ in an adapted chart and
$n_Q=\sum_i n_i$. Choose
\[
 a_Q=\max\{1,\lfloor\max_i n_i/M_0\rfloor\},\qquad
 e_i=\lfloor n_i/a_Q\rfloor,\qquad e=\sum_i e_i .
\]
This gives a nonzero pattern with $e_i\le 2M_0$. In a local parameter
$z$ cutting out the lifted mark take $G=\mathbf z^{a_Q}$ where
$\mathbf z$ is its Witt value. The remaining powers and units go into
the $Y_i$ of \eqref{eq:power}. Evaluate \eqref{eq:translate} on the
universal jet over the discrete valuation ring formed by adjoining
independent positive slots to the local ring of $B$ at $Q$ and
localizing at $z_0=0$. Its generic base misses $J$. Since
$\ord G_0=a_Q$, coefficientwise vanishing at $Q$ is at least
$a_Q(b_e-K_0P)$, with $K_0=2M_0+m+1$.

Write $V$ for the sum of the orders of coefficientwise vanishing at
these contacts. The elementary bounds
\[
 n_Q-a_Q e\le n(a_Q-1),\qquad \sum_Q a_Q\le\deg y^*E,\qquad
 \sum_Q(a_Q-1)\le \deg y^*E/M_0
\]
give
\begin{equation}\label{eq:lower}
 \frac V{D_*}\ge \deg y^*E-\#y^{-1}E
 -\left(\frac{n+1}{M_0}+\delta+\frac1{D_*}+\frac{K_0}A\right)\deg y^*E .
\end{equation}
Indeed the subtraction of $a_Q$ in $a_Q(e-1)$ costs one plus
$a_Q-1$, independently of the number of branches. By \eqref{eq:curve},
\[
 \frac V{D_*}\le -\deg y^*K_Y+\frac{h_y}q+
          \frac{m+3}A\deg y^*J+\Lambda\pos{2g(B)-2}.
\]
All degrees in these inequalities can now be read in characteristic
zero. Choose $q$ with $1/q<\eta/3$, then $M_0,\delta$ with
$C_E((n+1)/M_0+\delta)<\eta/3$. Fix the auxiliary varieties,
then $m$ sufficiently large, and $A$ sufficiently large and divisible
that the remaining errors proportional to $h_y$ total at most
$\eta h_y/3$. This proves the proposition with $c=\Lambda$.
\end{proof}

We need uniformity for a varying target. Suppose the pair and
embedding are given over an algebraically closed extension of a
characteristic-zero field. For fixed $\eta$ we may include the
auxiliary data in a finite-type parameter model and use the same
$d_0,c$ on a nonempty open of that model. Indeed the resolutions,
flags, charts, morphisms, divisor comparisons and hyperplane sections
used for the cohomology bounds all spread over a single finitely
generated ring. After localization their numerical bounds are uniform,
so the choices of $m,A$ and the bound in \cref{lem:low} are uniform.
A given characteristic-zero fibre and its curve can be spread further
over the image of this ring, with the finitely many extra data for
the curve. The prime may be chosen separately for each curve.

\subsection{Generic systems}

The test excludes curves in hypersurfaces that can move with the
curve. To remove it we distinguish fixed constants from varying
constants, as in the descent of \cite[\S8]{BL}.

Fix an algebraically closed field $k$ of characteristic zero, an
ultrafilter $\cU$ on an index set, and positive scales $H_i$ tending to
infinity along $\cU$. We say a property holds almost everywhere if
its set of indices belongs to $\cU$. Take all limits along $\cU$.
Let $B_i$ be smooth projective integral curves with $g(B_i)=o(H_i)$.
Put
\[
                k'=\prod_{\cU} k,\qquad F'=\prod_{\cU} k(B_i).
\]
These are fields of sequences modulo equality almost everywhere.
The first is algebraically closed, by taking roots componentwise.
Maps $y_i:B_i\to Y$ give a point $y\in Y(F')$ by their values at
the generic points. We call the system generic over $k$ if the point
avoids each fixed proper closed subset defined over $k$.

For a fixed line bundle $M$ and a divisor $E$ we write
$h_M(y)=\deg y_i^*M$ and $N(E,y)=\#y_i^{-1}E$, leaving the index
implicit. Degree $O(H_i)$ in one projective embedding gives the same
bound in absolute value for every fixed line bundle, by ampleness.
The bound persists under a fixed rational map defined at the point.
Indeed write the map there by forms of a common degree and remove
common zeros on the curves.

\begin{proposition}\label[proposition]{prop:generic}
For a generic system over $k$ of degree $O(H_i)$ on a smooth
projective pair $(Y,E)$ as above,
\begin{equation}\label{eq:generic}
               h_{K_Y+E}(y)\le N(E,y)+o(H_i).
\end{equation}
\end{proposition}
\begin{proof}
Let $W$ be the integral locus of $y$ over $k'$ in $Y_{k'}$, that is,
its smallest closed subvariety over $k'$. Resolve $W$ to a smooth
projective $Z$ so that the reduced inverse image $\Delta$ of $E$ is
simple normal crossings. Denote the composite by $\phi:Z\to Y_{k'}$.
The lift $z\in Z(F')$ is generic over $k'$.

Represent the varieties and maps by families over the indices.
Concretely, take a finitely generated $k$-subalgebra of $k'$ over
which the data spread, representing its generators by sequences.
Each finite list of relations and open conditions holds almost
everywhere by the definition of the field quotient. Representatives
of $z$ give maps $z_i:B_i\to Z_i$ by properness, with
$\phi_i z_i=y_i$. The rational inverse on $W$ is given at its generic
point by forms of fixed degree with coefficients in $k'$. Their
representatives have coefficients in $k$ on each curve, so
$\deg z_i^*H_Z=O(H_i)$ for the chosen embedding line $H_Z$.
The support identity for the boundary spreads as well.

For any fixed degree the curves on $Z_i$ pass the hypersurface test
almost everywhere. Otherwise choose violating forms for those indices.
Their coefficients define a form over $k'$ vanishing at $z$ and
nonzero on $Z$, the latter witnessed by points of nonvanishing in
the fibres. This contradicts genericity over $k'$. Enlarge the
parameter algebra for the uniformity after \cref{prop:test}, keeping
the embedding fixed. For each fixed $\eta>0$ the proposition applies
almost everywhere. Dividing by $H_i$ and letting $\eta$ tend to zero
gives
\[
             h_{K_Z+\Delta}(z)\le N(\Delta,z)+o(H_i).
\]
Here a degree for data over $k'$ means the degrees of the
representatives. If $\dim Z=0$ the bound holds directly.

It remains to compare canonical classes, since $W$ could have smaller
dimension than $Y$. Descend $Z,\Delta,\phi$ to a finitely generated
field $k_0/k$ in $k'$, writing $Z_0,\Delta_0$ for the descended pair.
The map $Z_0\to Y$ is dominant over $k$ by genericity of $y$ over $k$.
Pullback of logarithmic differentials lands in the middle of
\[
 0\to\OO_{Z_0}\otimes_{k_0}\Omega^1_{k_0/k}
 \longrightarrow\logcot{Z_0/k}{\Delta_0}
 \longrightarrow\logcot{Z_0/k_0}{\Delta_0}\to0 .
\]
Use adapted coordinates for exactness and the monomial pullbacks of
boundary equations up to units for regularity. Set $a=\dim Y$ and
$b=\dim Z$. The pullback has generic rank $a$ by dominance in
characteristic zero and its relative projection has rank $b$ by
birationality onto $W$. In the $a$-th exterior power project onto
the quotient with $b$ relative factors. This quotient is canonical,
since all terms have at least $a-b$ base factors. The result is
nonzero by the two ranks. Taking a nonzero component in the constant
exterior power of base differentials and extending to $k'$ gives
\[
                     \phi^*(K_Y+E)\longrightarrow K_Z+\Delta
\]
nonzero. The effective zero divisor misses the generic point $z$.
Spreading this map gives the desired degree comparison on almost all
curves. The two counts agree by equality of supports.
\end{proof}

\section{Subspaces of logarithmic differentials}\label{sec:planes}

We work over $\CC$ until the end of the proof of \cref{thm:cot}.
We first recall how the slope argument of \cite[\S9]{BL} passes from
a top form to the determinant of a fixed subsheaf. We then pass to
arbitrary subspaces varying along the curves. At this step the support
of the residues has to be replaced by a test on their sum.

\subsection{Fixed subsheaves}

For a generic system $z_i:B_i\to Z$ of degree $O(H_i)$ in the setting
of \cref{sec:base}, set
\[
               \alpha\cdot M=\lim_{\cU}\deg z_i^*M/H_i .
\]
This is a numerical curve class by intersection with the curves and
finite dimensionality of numerical divisor space. It is movable in
the sense of \cite{GKP}, since it is nonnegative on every effective
divisor by genericity.

\begin{lemma}\label[lemma]{lem:fixed}
Let $Z$ be smooth integral projective, $\Delta=\sum_j\Delta_j$ simple
normal crossings, and $\cG\subset\logcot{Z}{\Delta}$ a nonzero
coherent subsheaf. Let $I$ be the set of branches where the residue
on $\cG$ is generically nonzero. Then
\begin{equation}\label{eq:fixed}
       \alpha\cdot\det\cG\le
          \sum_{j\in I}\lim_{\cU} N(\Delta_j,z)/H_i .
\end{equation}
The determinant is the double dual of the top exterior power.
\end{lemma}
\begin{proof}
Put $\Delta_I=\sum_{j\in I}\Delta_j$. A generically zero residue
vanishes identically as it takes values in the structure sheaf of the
branch. Thus $\cG\subset P_Z=\logcot{Z}{\Delta_I}$ by the residue
sequence. Suppose \eqref{eq:fixed} fails.

\paragraph{The nonnegative part.}
Use the Harder--Narasimhan filtration for slope
$\mu_\alpha(\cF)=\alpha\cdot\det\cF/\rk\cF$. We use its existence
and additivity of maximal slopes for reflexive tensor products from
\cite[Corollary 2.27 and Theorem 4.2]{GKP}, valid for all movable
classes on smooth projective varieties. Minimum slopes add as well
by duality in codimension one. A generically nonzero map requires
the minimum slope of the source to be at most the maximum slope of
the target, by considering its image.

Let $\cH$ be the saturated term consisting of all factors of $P_Z$
of nonnegative slope, including zero. Then
\[
           \alpha\cdot\det\cH\ge\alpha\cdot\det\cG>0.
\]
Indeed the image of $\cG$ in $P_Z/\cH$ has nonpositive degree.
The quotient $\cH/(\cG\cap\cH)$ has nonnegative degree since its
torsion-free part is a quotient of $\cH$ and its divisorial torsion
contributes an effective class.

\paragraph{First integrals.}
Put $a=\rk\cH$. We claim that $a$ rational functions have differentials
spanning $\cH$ at the generic point. For $a=\dim Z$ take a
transcendence basis. Otherwise
$\cF_0=(P_Z/\cH)^\vee\subset T_Z(-\log\Delta_I)$ has positive
minimum slope. The quotient $P_Z^\vee/\cF_0$ embeds in $\cH^\vee$
and has maximal slope at most zero. The Lie bracket modulo $\cF_0$
is a tensor map from $\cF_0\otimes\cF_0$ to this quotient since log
vector fields are closed under bracket. It vanishes by the slope
signs and tensor additivity, working off codimension two and passing
to reflexive hulls. The saturation $\cF$ in $T_Z$ is involutive,
as can now be checked generically. Every positive-rank torsion-free
quotient of $\cF$ receives a generically surjective map from $\cF_0$.
The determinant added to that of the image is effective. Thus
$\mu_{\alpha,\min}(\cF)>0$.

The algebraicity criterion of Campana and P\u{a}un
\cite[Theorem 1.1]{CP} applies to this foliation on the smooth
complex projective variety $Z$. It gives algebraic integrability.
In particular the generic space of $\cF$ is the relative tangent
space of a rational map to the space of leaf closures. To see this,
take in each Hilbert scheme the closure of the set parametrizing
closures of general leaves. Some irreducible component has a
dominating universal family, since there are countably many Hilbert
polynomials and $\CC$ is uncountable. General members are integral
of the leaf dimension and tangent to the foliation on the common
regular locus. Tangency holds by the closed differential condition
on the relative smooth locus and density of the original members.
Evaluation from the dominating family is generically one-to-one
by uniqueness of the local leaf germ, hence birational in
characteristic zero. A transcendence basis of the parameter space
gives the required rational functions on $Z$.

\paragraph{Comparing residues.}
Resolve the graph of the resulting dominant rational map to $\PP^a$.
Apply weak toroidalization \cite[Theorem 1.1]{ADK} to the resulting
morphism, prescribing the inverse image of $\Delta_I$ in the source.
We obtain smooth projective modifications $\psi:Z'\to Z$ and
$Y'\to\PP^a$ and a toroidal morphism
\[
        g:(Z',\Delta')\longrightarrow(Y',E'),\qquad
        \Supp\psi^{-1}\Delta_I\subset\Delta'
\]
with simple normal crossings boundaries. The logarithmic map
$g^*\logcot{Y'}{E'}\to\logcot{Z'}{\Delta'}$ is a subbundle.
In completed toroidal coordinates, keeping also the invertible torus
coordinates, the matrix is the integer exponent matrix. Its generic
rank is $a$ by dominance and separability, so it has a unit maximal
minor. Faithful flatness gives the assertion locally.

The inclusion $\det\cH\to\bigwedge^a P_Z$ extends through codimension
two. Its log pullback belongs generically to the determinant of the
subbundle just constructed by the choice of first integrals. The
quotient is locally free, so the factorization holds everywhere.
This gives a nonzero map
\[
                  \psi^*\det\cH\longrightarrow g^*(K_{Y'}+E')
\]
with zero divisor $V$. We claim the support inclusion
\begin{equation}\label{eq:support}
               g^{-1}E'\subset\psi^{-1}\Delta_I\cup\Supp V.
\end{equation}
At a point above $E'$ a local boundary equation pulls back to a
monomial with some positive exponent times a unit. Its logarithmic
differential has a nonzero residue. The subbundle fibre therefore
does not lie in the image of ordinary differentials in the log fibre.
Its determinant line meets the corresponding exterior power of
that image only in zero, since a nonzero decomposable vector
determines its plane. Away from $\psi^{-1}\Delta_I$ the determinant
from $\cH$ belongs to that exterior power. This proves
\eqref{eq:support}.

Lift $z$ to $z'$ and put $y'=g(z')$. Both systems are generic of
degree $O(H_i)$ by birationality, dominance and the degree bound
for rational maps. By \cref{prop:generic} and \eqref{eq:support},
\begin{align*}
 h_{\det\cH}(z)+h_V(z')&=h_{K_{Y'}+E'}(y')\\
 &\le N(E',y')+o(H_i)\\
 &\le\sum_{j\in I} N(\Delta_j,z)+h_V(z')+o(H_i).
\end{align*}
Cancellation and division by $H_i$ contradict the assumed failure.
\end{proof}

\subsection{Varying subspaces and cancellation}

For a generic system $y_i:B_i\to Y$ of degree $O(H_i)$, let
$U_i\subset\cV_{y_i}$ be any saturated subbundle. At a contact $Q$
write $n_a=\ord_Q y_i^*E_a$ for the orders on the branches of $E$.
Set
\[
        \rho_Q=\sum_{n_a>0}n_a\res_a:\cV_{y_i}|_Q\to\CC .
\]
For instance $d\log z_1-d\log z_2$ has zero value under this
functional when the two orders are equal. We count $Q$ only when
$\rho_Q|_{U_i|_Q}\ne0$.

\begin{lemma}\label[lemma]{lem:planes}
In this setting
\begin{equation}\label{eq:planes}
         \deg U_i\le\#\{Q:\rho_Q|_{U_i|_Q}\ne0\}+o(H_i).
\end{equation}
\end{lemma}
\begin{proof}
We use the residue tests and blowups of \cite[Proposition 10.4]{BL},
passing from lines to planes of any rank.
It suffices to rule out a violation by a fixed positive multiple
of $H_i$. Pass to a fixed positive rank $l$ along $\cU$. The maps
$\xi_i=(y_i,U_i)$ to the Grassmann bundle of $l$-planes in
$\logcot{Y}{E}$ have degree $O(H_i)$. Indeed for its tautological
subbundle $M$ and projection $p$ the line
$b p^*H-\det M$ is ample for $b$ large by the Pl\"ucker embedding.
Its degree is at most $b\deg y_i^*H$ since $\deg U_i>0$ in a
violation. The locus of $\xi$ over $\CC$ dominates $Y$ by genericity.

Fix an integer $N_0\ge1$. For every nonnegative integral vector
$(n_a)$ of sum between $1$ and $N_0$, form in the Grassmann bundle
the closed set over $\bigcap_{n_a>0}E_a$ cut out by vanishing of
$\sum n_a\res_a$ on $M$. Resolve the locus of $\xi$ and principalize
these finitely many test ideals and the inverse boundary. We obtain
a smooth projective $Z_0$ with simple normal crossings boundary
$\Delta_0$ such that the inverse images of the test sets and of $E$
are unions of boundary components. The generic point avoids these sets.
This property persists under blowups of boundary strata with reduced
total boundary.

On any such further model $(Z,\Delta)$ let $f:Z\to Y$ denote the
map and $z$ the lift of $\xi$. The lift is generic of degree $O(H_i)$
for each fixed model. The composite
\[
           M|_Z\to f^*\logcot{Y}{E}\to\logcot{Z}{\Delta}
\]
is generically injective by dominance in characteristic zero. Its
image is isomorphic as a sheaf to $M|_Z$. Apply \cref{lem:fixed}
to that image. The left side is $\lim_{\cU}\deg U_i/H_i$.

Suppose a place meets only one component $\Delta_j$ upstairs,
with order $l>0$. Write $d_{ja}=\ord_{\Delta_j}f^*E_a$.
Then $n_a=l d_{ja}$. If $\Delta_j$ contributes on the right of
\eqref{eq:fixed}, its generic residue
$\sum_a d_{ja}\res_a|_M$ is nonzero. Thus when $\sum n_a\le N_0$
the corresponding test misses the generic point of $\Delta_j$.
It misses the entire single-component open there since its inverse
image is a union of components. This place is counted in
\eqref{eq:planes}. Saturation identifies the fibre of $U_i$ at the
contact with the specialized plane.

Any place contributes at most $s=\dim Z_0$ to the sum in
\eqref{eq:fixed}. The places of total order greater than $N_0$
downstairs cost at most $s h_E(y)/N_0$ before normalization.
To control crossings upstairs take $M_1$ rounds of blowups. In each
round separate the strict transforms of all pairs of components
present at its start by successively blowing up their intersections
when nonempty. These centres are smooth of codimension two and the
boundary remains simple normal crossings. Separated components stay
disjoint. When a lifted curve meets a centre with orders $l_1,l_2>0$,
its reduced boundary order drops by $\min(l_1,l_2)$, since the old
boundary pulls back to the new one plus the exceptional divisor.
A place meeting at most one component is untouched thereafter.
A final crossing must have met a centre in each round, so its initial
boundary order exceeded $M_1$. Such places cost at most
$s h_{\Delta_0}(z_0)/M_1$ for the initial lift $z_0$. Divide by
$H_i$ and take the ultralimit. First let $M_1\to\infty$ for fixed
$N_0$, then let $N_0\to\infty$. This proves \eqref{eq:planes}.
\end{proof}

For a map $y:B\to Y$ put
$\cW_y=\ker\theta_{y/\mathrm{id}_B}$. In local coordinates it is
the kernel of the residue functionals $\rho_Q$ at the contacts.
For a subsheaf $U'_i\subset\cW_{y_i}$, its saturation $U_i$ in
$\cV_{y_i}$ loses at least one degree on passing to $U'_i$ at each
point counted in \eqref{eq:planes}. Indeed $U'_i$ lies in the kernel
of a surjection from $U_i$ onto the residue field at each such point.
Thus, writing $\mu_{\max}$ for maximum slope on a curve,
\begin{equation}\label{eq:W}
                 \pos{\mu_{\max}(\cW_{y_i})}=o(H_i).
\end{equation}
Here we assume $\dim Y>0$ and use the first Harder--Narasimhan
subbundle at each index. The
Grassmannian argument treats its entire rank.

\section{Covers and the differential of a label}\label{sec:cover}

For the diagram of \cref{thm:cot} put
$\cW_{x/\pi}=\ker\theta_{x/\pi}$. Equivalently, a local section of
$\cV_x$ lies in $\cW_{x/\pi}$ if its differential along the curve,
divided by $d\pi$, is regular as a section of $\pi^*\Omega_B^1$.
We will compare these bundles on two different targets.

\begin{lemma}\label[lemma]{lem:label}
Let $a:V\to Z$ be a finite dominant map from a normal integral variety
to a smooth one, \'etale off a simple normal crossings divisor
$\Delta$ on $Z$. Let $f:V\to Y$ be dominant with
$f^{-1}E\subset a^{-1}\Delta$ in support. There is a regular map
\begin{equation}\label{eq:label}
          f^*\logcot{Y}{E}\longrightarrow a^*\logcot{Z}{\Delta}
\end{equation}
equal to $(da)^{-1}df$ on the \'etale open, in cotangent notation.
It is generically injective.

Suppose $z:B\to Z$ and $\widetilde z:C\to V$ satisfy
$a\widetilde z=z\pi$, $f\widetilde z=x$, and the generic point of $C$
maps into the \'etale open over $Z\setminus\Delta$ where
\eqref{eq:label} has full rank. Then there is an injection
\begin{equation}\label{eq:inj}
                        \cW_{x/\pi}\hookrightarrow\pi^*\cW_z .
\end{equation}
\end{lemma}
\begin{proof}
It suffices to check regularity of \eqref{eq:label} at codimension
one, since both bundles are locally free and $V$ is normal.
At the generic point of a prime above $\Delta$ the source of $a$
is smooth, and the prime lies over the generic point of a single
branch. Write $a^*t=u^e v$ for uniformizers $t,u$ and a unit $v$.
The logarithmic differential has normal coefficient $e$ modulo $u$.
On tangential differentials the residue field extension is finite
separable, so the tangential block is invertible. Hence logarithmic
pullback by $a$ is an isomorphism there with reduced boundary upstairs.
Each boundary equation on $Y$ pulls back to a power of $u$ times a
unit at this prime. Thus log pullback by $f$ is regular in the same
bundle. This proves regularity, and dominance in characteristic zero
gives generic injectivity.

Pull back \eqref{eq:label} to $C$. Composing with $\pi^*dz$ yields
$dx/d\pi$ as rational differentials with values in $\pi^*\Omega_B^1$,
by the chain rule on the generic point. Inside $\pi^*\cV_z$, the
preimage of the regular lattice $\pi^*\Omega_B^1$ under $\pi^*dz$
is precisely $\pi^*\cW_z$. This follows by flat pullback of the kernel
defining $\cW_z$, or by using a parameter on $B$ to divide by its
differential. Thus the map sends $\cW_{x/\pi}$ into $\pi^*\cW_z$.
It is injective since it has full rank generically on $C$.
\end{proof}

\subsection{Descent of the maximum degree}

The following observation works on a curve and also on the
higher-dimensional bases used below. It permits arbitrary extensions
of the field over which a subspace is defined.

\begin{lemma}\label[lemma]{lem:descent}
Let $W$ be a normal integral projective variety of positive dimension
over a characteristic-zero field $k$, with an ample polarization $P$. Give a
finite-dimensional $k(W)$-space $V$ lattices at the prime divisors
of $W$, coming from a vector bundle in codimension one with changes
at finitely many primes. Give a subspace $U$ the intersection
lattices and write $d_W(U)$ for its determinant degree against
$P^{\dim W-1}$. Include the zero subspace with degree zero.
If $\gamma:W'\to W$ is a finite cover by a normal integral variety,
with all lattices and the polarization pulled back, then
\[
         \max_{U'} d_{W'}(U')=(\deg\gamma)\max_U d_W(U).
\]
\end{lemma}
\begin{proof}
Compute the degree with a rational determinant frame, taking its
orders in the determinant lattices. The projection formula multiplies
degrees of extended subspaces by $\deg\gamma$, since a saturated
submodule over a discrete valuation ring is a direct summand and
stays saturated. Degrees are bounded above. In a rational basis
all the lattices are contained in a sum of copies of $\OO_W(A)$
in codimension one for a fixed sufficiently large effective Cartier
divisor $A$. Take exterior powers and a nonzero coordinate. Thus a
maximum exists by integrality. For two subspaces,
\[
 d_W(U_1\cap U_2)+d_W(U_1+U_2)\ge d_W(U_1)+d_W(U_2).
\]
Indeed the sum of the two lattices is contained in the intersection
lattice of the sum, and the kernel of addition is the lattice of
the intersection. This proves uniqueness of the maximizer of
largest dimension. For a Galois cover that maximizer upstairs is
invariant, hence descends as a vector subspace by field descent.
This proves equality. For a general cover pass to a Galois closure,
using the lower bound under extension at both steps.
\end{proof}

\subsection{Proof of the cotangent inequality}

\begin{proof}[Proof of \cref{thm:cot}]
First work over $\CC$ and allow the error $c(1+g(B))$ in place
of $c\pos{2g(B)-2}$. It suffices to bound $\deg U'$ by the error
$\eps h+c(1+g(B))$ for every subsheaf $U'\subset\cW_{x/\pi}$.
Indeed take $U'=U\cap\cW_{x/\pi}$ and use the exact sequence with
quotient $\theta_{x/\pi}(U)$.

Suppose this fails. For each proper closed subset containing $E$
and positive integer $l$ choose a violation outside that subset
with $c=l$. Use an ultrafilter containing the tails for inclusion
of closed sets and increase of $l$, possible since finite unions
stay proper. We obtain a generic system $x_i:C_i\to Y$.
For some fixed $b$ the bundle $\logcot{Y}{E}$ embeds as a subbundle
of a sum of copies of $bH$, by global generation of its twisted
dual. Thus $\deg U'_i\le (\dim Y)b\deg x_i^*H$. It follows that
$H_i=\deg x_i^*H$ tends to infinity and $g(B_i)=o(H_i)$.

We use the space of conjugates as in \cite[\S10.5]{BL}.
Over $\CC(B_i)$ take the distinct conjugates of the point defined
by $x_i$ at the generic point of $C_i$. Their number $d\le r$ is
fixed along the ultrafilter. The unordered conjugates give maps
$B_i\to\Sym^d Y$ of degree $O(H_i)$ in a fixed projective embedding.
Indeed on a Galois closure of $\CC(C_i)/\CC(B_i)$ of degree at most
$r!$ each conjugate has degree $O(H_i)$. Use the fixed quotient map
from $Y^d$ and divide by the covering degree. Taking distinct
conjugates also handles a point defined over a proper intermediate
field.

Resolve the integral locus of this system over $\CC$ to $Z$, with
a simple normal crossings divisor $\Delta$ containing the inverse
images of the collision locus and the locus of a label in $E$.
The generic tuple avoids these closed sets. The lifts $z_i:B_i\to Z$
are generic over $\CC$ and have degree $O(H_i)$ by the rational
inverse. Over $Z\setminus\Delta$ choosing one label is a finite
\'etale cover. Take the normalization in its generic algebra.
It has a map to $Y$ since the incidence is finite, given by the
addition map
\[
           Y\times\Sym^{d-1}Y\longrightarrow\Sym^dY .
\]
Indeed one can close the incidence over $Z$ and normalize. The
generic point of $C_i$ selects a label, giving by properness a map
$\widetilde z_i$ to the normalization. On a fixed component $V$
used almost everywhere we have $a\widetilde z_i=z_i\pi_i$ and
$f\widetilde z_i=x_i$. The label map $f$ on this component is
dominant by genericity of $x_i$. The rank-drop locus of
\eqref{eq:label} has proper closed image in $Z$ by finiteness.
Genericity of $z_i$ therefore gives \eqref{eq:inj} almost everywhere.

By \eqref{eq:inj} and \cref{lem:descent} applied to $\cW_{z_i}$
on $B_i$, the degree of $U'_i$ is at most $\deg\pi_i$ times the
largest degree of a subsheaf of $\cW_{z_i}$. Thus by \eqref{eq:W},
\[
       \deg U'_i\le(\dim Z)(\deg\pi_i)
                        \pos{\mu_{\max}(\cW_{z_i})}=o(H_i),
\]
a contradiction.

For $g(B)\ge2$ absorb $1+g(B)$ into a constant times $2g(B)-2$.
When $g(B)\le1$ choose self-maps $\beta:B'\to B$, $B'\simeq B$,
of arbitrarily large degree $N$, unramified over the branch values
of $\pi$. Use powers on the projective line with the two branch
values chosen outside the given finite set, or multiplication on
an elliptic curve. The fibre product with $C$ is smooth, since at
each point one of the two maps is \'etale. On each connected
component $C'$ with maps $\gamma:C'\to C$, $\pi':C'\to B'$ the
degree of $\pi'$ is at most $r$. The chain rule gives
$\gamma^*\cW_{x/\pi}\subset\cW_{x\gamma/\pi'}$, since a regular
base differential remains regular. Pull back $U'$ and sum the
bounds over the at most $r$ components. The degrees on $C$ are
multiplied by $N$ and the total genus error is bounded independently
of $N$. Division by $N$ and passage to the limit remove this error.

Finally take any algebraically closed field of characteristic zero.
Embed a finitely generated field of definition of the fixed data into
$\CC$. Over $\CC$ enlarge the exceptional set to a proper hypersurface
section of some degree $l$ in a fixed embedding. If no such section
works over the given field with the same constant, finitely many
violating images together with $E$ already lie in no such section,
by finite dimensionality of the space of forms restricted to $Y$.
This is witnessed by an evaluation minor at finitely many points.
Descend this configuration, including the subsheaves and maps, to
a finitely generated extension and embed it into $\CC$ extending
the original embedding. Degrees, genera, the evaluation rank and the
lengths of the differential images persist by field extension.
This contradicts the complex result and proves \eqref{eq:cot}.

For \eqref{eq:stable} apply \cref{lem:descent} to the lattices of
$\cW_{x/\pi}$ on $C$. Flatness makes the kernel of the pulled-back
functional equal to $\gamma^*\cW_{x/\pi}$. The left numerator in
\eqref{eq:stable} is the degree of $U\cap\gamma^*\cW_{x/\pi}$,
bounded by the maximum degree upstairs. Downstairs the maximum is
bounded by \eqref{eq:cot} with zero image length.
\end{proof}

\section{Function fields and varying cotangent subspaces}\label{sec:fields}

We now allow $B$ to be a smooth projective geometrically integral
variety of dimension $b\ge1$ over a characteristic-zero field $k$.
Fix an ample line bundle $P_B$ and set $K=k(B)$. For a finite
extension $L/K$ write $\pi:W\to B$ for the normalization and
$d=[L:K]$. For a prime divisor $Q$ of $W$ put
\[
                  w_Q=Q\cdot(\pi^*P_B)^{b-1},
\]
and use the same convention for degrees of divisors on $B$. For $b=1$
these are residue degrees over $k$.

A line bundle on a proper $K$-variety gives a height by extending it
to a proper model over $B$, pulling back by the rational section on
$W$, intersecting with $(\pi^*P_B)^{b-1}$ and dividing by $d$.
The section is defined in codimension one by properness. One can
always take a further model for the extension. For example, extend
the line on a dense base open to a coherent sheaf and close the
generic rank-one quotient in its projectivization. The same
construction with a Grassmannian extends a vector bundle after a
modification. Heights for different choices differ by $O(1)$.
On a common normal model the difference of two extensions is a
vertical Cartier divisor up to linear equivalence. It is bounded
above and below by pullbacks of a fixed effective divisor on $B$
and its negative, using a sufficiently large multiple of a
hypersurface containing the images of the finitely many vertical
components. The normalized intersection of a pulled-back base
divisor is its base degree. This also proves functoriality and the
lower bound $-O(1)$ for an effective divisor off its support, by
taking a model on which the section extends after a vertical twist.

For $L=K(x)$ write
\[
 d_K(x)=d^{-1}\sum_Q (e_Q-1)w_Q,\qquad
 N^{(1)}_{K,S}(D,x)=d^{-1}
     \sum_{\substack{\pi(Q)\notin S\\x(Q)\in\overline D}} w_Q ,
\]
using a fixed proper model $\cX$ of $X$ and the ramification indices
$e_Q$. Now $S$ is a finite set of prime divisors of $B$.
The equality $\sum_{Q\mid v}e_Qw_Q=d\deg v$ shows that changing the
model affects the count by $O(1)$, since models agree over a dense
base open.

\subsection{The local image}

Assume $X,D,A$ are as in \cref{thm:vojta} over this $K$. Choose
a dense open $B^\circ$ over which $\cX$ is smooth with relative
normal crossings boundary $\overline D$, so logarithmic differentials
are locally free with the usual absolute-relative exact sequence.
We call primes over this open good. For $x\notin D$ and an
$L$-subspace
\[
                  U\subset x^*\logcot{X/K}{D}
\]
of dimension $a$, let $h_{\det M}(x,U)$ be the height of the point
in the Grassmann bundle of $a$-planes for the determinant of the
tautological \emph{subbundle} $M$. At a good prime $Q$ of $W$ let
$U_Q$ be the saturated extension of $U$ in the pulled-back relative
logarithmic cotangent bundle over $\OO_{W,Q}$. Set $\delta_Q=1$ at a
contact and $0$ otherwise. Taking absolute differentials of the map
$\widetilde x:W\dashrightarrow\cX$ gives a well-defined map
\begin{equation}\label{eq:local}
 \theta_Q:U_Q\longrightarrow
 \frac{\Omega^1_{W/k}(\log(\delta_Q Q))_Q}
      {d\pi(\pi^*\Omega^1_{B/k})_Q}.
\end{equation}
Indeed a relative form can be lifted to an absolute form and the
ambiguity belongs to the denominator. All these sheaves are computed
on smooth opens through the relevant generic points. We write
$\logcot{W/k}{0}$ for ordinary differentials.

The target is cyclic of length $e_Q-1+\delta_Q$. In fact parameters
along the base divisor give a basis of the tangential differentials
upstairs modulo the normal direction, by separability of the residue
extension. A transverse parameter pulls back to $u^{e_Q}v$ with $v$
a unit. After eliminating the tangential directions the normal
coefficient has order $e_Q-1$ in the ordinary frame and $e_Q$ in
the logarithmic frame. At a contact a boundary parameter with positive
order gives a unit log coefficient, so for the full space the image
has length $e_Q$. At a good noncontact the cokernel for the full
space is $(\Omega^1_{W/\cX})_Q$ by the differential sequence for the
map $\widetilde x$.

We also allow $U$ to be defined over an arbitrary finite extension
$L'/L$. At $Q'$ over a good $Q$ on the normalization $W'$ in $L'$,
extend the map \eqref{eq:local} for the full cotangent space by
scalars from $\OO_{W,Q}$ to $\OO_{W',Q'}$ and restrict it to the
saturated lattice of $U$. Denote the resulting map by $\theta_{Q'}(U)$.
Write $w_{Q'}$ for the intersection weight from $B$. Set
\begin{equation}\label{eq:cost}
 \mathcal E(x,U)=
 \frac1{[L':K]}\sum_{Q'\ {\rm good}}
      w_{Q'}\,\length\im\theta_{Q'}(U).
\end{equation}
This is independent of the defining extension. Under further
extension, saturation persists and local image lengths multiply
by the relative ramification indices, by flatness. The map in
\eqref{eq:cost} always uses the differential formed over the
point field $L$. This convention parallels the Euler pairing of
\cite[(11.1)]{BL}.

\begin{theorem}\label{thm:fields}
Fix $r\ge1$ and $\eps>0$. There is a proper closed set $Z\supset D$
in $X$ such that for all $x\notin Z$ of degree $d\le r$ and all the
algebraic subspaces $U$ above, without any bound on $[L':L]$,
\begin{equation}\label{eq:fields}
 h_{\det M}(x,U)\le\mathcal E(x,U)+\eps h_A(x)+O(1).
\end{equation}
The constant is uniform in $x$ and $U$. In particular,
\begin{align}
 h_{K_X+D}(x)+
 \frac1d\sum_{\substack{Q\ {\rm good}\\\delta_Q=0}}
           w_Q\,\length (\Omega^1_{W/\cX})_Q
 &\le d_K(x)+N^{(1)}_{K,S}(D,x) \notag\\
 &\quad+\eps h_A(x)+\deg S+O(1).
 \label{eq:defect}
\end{align}
\end{theorem}

\begin{proof}
First take $L'=L$ and suppose $k$ is algebraically closed and
$P_B$ very ample.
We will apply \cref{thm:cot} to a fixed smooth total space.
Use the fixed proper model $\cX$ of $X$ over $B$.
By Chow's lemma and resolution of singularities with principalization
take a smooth projective integral $\cY$ mapping properly and
birationally to $\cX$ with $\cE$ the reduced inverse boundary
simple normal crossings. Write $p:\cY_K\to X$ for the generic-fibre
map. Fix a very ample $H$ on $\cY$. By bigness choose $m_0>0$
such that $m_0p^*A-H|_{\cY_K}$ has an effective representative.
Exclude from $X$ the complement of the isomorphism open of $p$ and
the image of that representative. The lift $x'$ then satisfies
\begin{equation}\label{eq:comp}
                       h_H(x')\le m_0h_A(x)+O(1).
\end{equation}
Use \cref{thm:cot} for $(\cY,\cE,H)$ with error coefficient
$\eps/m_0$. Exclude also the image by $p$ of the generic fibre of
its exceptional set. This image is proper by birationality.
The excluded set is independent of the plane $U$.

\paragraph{Lifting a relative plane.}
Over $B^\circ$ form the relative Grassmann bundle on $\cX$ and
pull it back to $\cY$. On this product let $M^+$ be the inverse
image of the tautological plane in the absolute log cotangent
bundle of $\cX$. It has determinant
$\det M+\pi_B^*K_B$ in additive notation, with $\pi_B$ the
structure map to $B$. Logarithmic pullback gives a regular map
\begin{equation}\label{eq:lift}
                 M^+\longrightarrow \logcot{\cY/k}{\cE}
\end{equation}
with the target pulled back to the product. Boundary equations pull
back to units times monomials in the reduced inverse boundary, checked
\'etale locally. This argument also handles normal crossings with
branches permuted by monodromy. The map is injective over the
isomorphism open.

Take a proper compactification of this product over $\cY$ and
extend $M^+$ as a vector bundle after a modification away from
$B^\circ$, using the quotient construction above. We may also retain
a map to a fixed proper model of the generic Grassmann bundle by
closing the graph. On a normal such compactification, twisting
the source by the negative of a fixed effective base divisor
clears every vertical pole of \eqref{eq:lift}. We may shrink
$B^\circ$ in these constructions. Omitting further primes from
the right of \eqref{eq:fields} only strengthens the bound.

\paragraph{Cutting down the base.}
For the given $x,U$ the rational point on this compactification
gives a map from $W$ off codimension at least two. If $b>1$ take
a general smooth complete intersection curve $B_1$ of $b-1$ members
of $|P_B|$. If $b=1$ take $B_1=B$. Its inverse image $C$ in $W$
is smooth, possibly disconnected. To justify the slicing, first remove
from $B$ the images of the singular and indeterminacy loci on $W$,
which have codimension at least two. For the finitely many ramification,
contact and bad divisors discard also the exceptional loci of their
generic descriptions above, intersections of distinct primes upstairs
and singular loci of their images. These discarded sets have
codimension at least two on $B$ by finiteness, using a common
image divisor when several primes lie over it. Bertini and
transversality allow the slice to avoid all these sets and to meet
the image divisors transversely. Along each prime the tangential
map is generically \'etale, so the pulled-back cutting equations
have independent differentials there, and the normal parameter $u$
remains a parameter on $C$. Off the branch locus smoothness follows
by \'etaleness. The curve has at most $r$ components, each mapping
to $B_1$ with degree at most $r$, and $g(B_1)$ is fixed by adjunction.
No component maps into the exceptional set in $\cY$, since its
inverse image on $W$ is proper and a general slice meets it in
at most finitely many points.

Restrict the extended, twisted $M^+$ to $C$ and denote its image
under \eqref{eq:lift} by $U^+$. The map is injective as a sheaf
on the curves since it is so at their generic points. In particular,
using the determinant identity and the fixed vertical twist,
\[
              d^{-1}\deg U^+=h_{\det M}(x,U)+O(1).
\]
Heights here are computed by intersection with the slice. The
normalized contribution of the base canonical class is fixed.

At good primes the contribution to the image length in
\eqref{eq:cot} is exactly $w_Q\length\im\theta_Q$ summed over
the intersection with $Q$. In detail, the differentials of the
cutting equations belong to the pulled-back base differentials.
Quotienting by them on both sides identifies the restriction of the
target in \eqref{eq:local} with the corresponding quotient on $C$,
also in the log frame since $u$ remains a parameter. The plane on
the Grassmann bundle specializes to the saturated plane over the
discrete valuation ring. The additional base forms in $M^+$ map to
zero in the quotient. At a general point of $Q$ the image ideal
in that cyclic module is a power of $u$, with the same exponent
as at its generic point, by shrinking along $Q$ before slicing.
The $w_Q$ transverse intersections therefore give the stated total.
Over each bad base divisor the sum of all lengths is at most $d$
times its degree by the bound $e_Q$ on each local length.

Apply \eqref{eq:cot} on the components and divide by $d$.
The genus terms, bad primes and vertical twists contribute $O(1)$.
The ample error is at most $\eps h_A(x)+O(1)$ by \eqref{eq:comp}.
This proves \eqref{eq:fields}. For ample $P_B$ use a fixed very
ample power and divide by the corresponding factor in all intersection
degrees.

\paragraph{Constants and the full determinant.}
For general $k$ extend constants to $\bar k$. The base stays integral.
The smooth generic target splits into finitely many disjoint integral
components with big polarizations, since the components are conjugate
and bigness persists under field extension. Enlarge their exceptional
sets by the finitely many conjugates needed for descent. The result
is still proper on each component. The normalization after constant
extension is normal by separability, with component degrees summing
to $d$. Its generic algebra is obtained by tensoring $K(x)$ with
$\bar k(B)$, and the coordinates generate each field factor over
$\bar k(B)$. Apply the preceding bound on each component, multiply by
its degree, sum and divide by $d$. Intersection degrees add, and
the differential lengths give the same weighted sums because
separable extension of constants preserves the uniformizers and
commutes with the differential maps and their images. This proves
the assertion over $k$ for $L'=L$.

\paragraph{Arbitrary fields of definition of the plane.}
Choose a vector bundle extending $\logcot{X/K}{D}$ on a proper
model, agreeing with the relative logarithmic differentials above
$B^\circ$, after shrinking this open if necessary. Its relative
Grassmann bundles compute all the determinant heights up to $O(1)$
uniformly in the fields of definition. At each prime of $W$ take
the corresponding lattice in the cotangent space at $x$. At good
primes replace it by the kernel of the full map \eqref{eq:local}.
Only finitely many lattices change for a given $x$. For these
modified lattices and their pullbacks to $W'$ one has
\[
 \frac{d_{W'}(U)}{[L':K]}=
           h_{\det M}(x,U)-\mathcal E(x,U)+O(1).
\]
Indeed the unmodified intersection lattices are exactly the
tautological ones by saturation, and intersecting with a kernel
subtracts the image length. Use \cref{lem:descent} with polarization
$\pi^*P_B$. The bound for the maximum downstairs follows from
\eqref{eq:fields} over $L$ in all ranks, enlarging the constant
for the zero subspace since $h_A$ is bounded below off a further
proper closed set by bigness. This proves \eqref{eq:fields} in general.

Take the whole relative cotangent space. Its determinant is $K_X+D$.
Use the local cokernel computation after \eqref{eq:local} and the
bound $\deg S$ for omitted contacts. This proves \eqref{eq:defect}
and, for $b=1$, \cref{thm:vojta}.
\end{proof}

\section{Discrepancies and examples}\label{sec:examples}

\subsection{Singular pairs}

We use log resolutions to express the corrections for singularities,
following Vojta \cite{Ideal} for ideals and Yasuda \cite{Yasuda} for log
pairs. We keep
the individual contact orders on a resolution, which yields a
signed local contribution even for a log canonical pair.

Retain the polarized field and the normalization of \cref{sec:fields}.
Let $X$ be normal, proper and integral and let $D$ be an effective
rational divisor with $K_X+D$ $\mathbf Q$-Cartier. Take a projective
smooth resolution $p:Y\to X$ with reduced simple normal crossings
divisor $E$ consisting of the strict transform of the support and
all exceptional divisors. Define $a_j$ by
\[
                K_Y+E=p^*(K_X+D)+\sum_j a_j E_j .
\]
These are the log discrepancies, including $1-\operatorname{coeff}D$
on strict transforms. On a smooth proper total model of $Y$ over $B$
take the effective Cartier closures of the $E_j$. For the lift $y$
of a point off the exceptional image and boundary, let $n_{Qj}$ be
the contact order with the closure of $E_j$ at $Q$. This is defined
at every prime of $W$ by the valuative criterion. Take the good open
small enough for the support identities to extend there.

\begin{corollary}\label[corollary]{cor:disc}
For $A$ big, $r$ fixed and $\eps>0$, outside a proper closed subset
and for $d\le r$ one has
\begin{equation}\label{eq:disc}
 h_{K_X+D}(x)\le d_K(x)+
 \frac1d\sum_{Q\ {\rm good}}w_Q
 \left(\mathbf 1_{\{\sum_j n_{Qj}>0\}}-\sum_j a_j n_{Qj}\right)
       +\eps h_A(x)+O(1)
\end{equation}
provided $a_j\ge0$ for all $j$. For arbitrary $a_j$ the same
inequality holds with the sum taken over \emph{all} primes $Q$.
In particular the usual truncated
bound holds for log canonical pairs with $X$ canonical away from
$\Supp D$, counting contacts with $\Supp D$.
\end{corollary}
\begin{proof}
Apply \cref{thm:fields} in full rank on $Y$ with $p^*A$ and use
the discrepancy identity. With the indicated closures,
$h_{E_j}(y)=d^{-1}\sum_Q w_Q n_{Qj}+O(1)$. This gives the formula
over all primes. If $a_j\ge0$ we may drop the negative contributions
at bad primes. Their truncated count is $O(1)$, proving
\eqref{eq:disc}. In the last assertion,
above the complement of $\Supp D$ every exceptional component present
has $a_j\ge1$. Hence any summand over that complement is nonpositive.
Over $\Supp D$ the expression in parentheses is at most one.
\end{proof}

\subsection{Ideal sheaves}

Let $X$ be smooth and complete and $\mathfrak a\ne0$ a coherent
ideal. On a log resolution $p:Y\to X$ put
$\mathfrak a\OO_Y=\OO_Y(-F)$ and $J=K_{Y/X}$. We use
$h_{\mathfrak a}(x)=h_F(y)+O(1)$ for the unique lift on the
isomorphism open and count the support of the ideal once at a
contact. Both conventions are independent of the resolution up to
$O(1)$ by passing to a common model. For a positive rational $t$ set
\[
 \mathcal I^-_t(\mathfrak a)
  =p_*\OO_Y\bigl(J-\lfloor(t-\delta)F\rfloor\bigr),
                   \qquad 0<\delta\ll1 .
\]
This is the multiplier ideal just below $t$.

\begin{corollary}\label[corollary]{cor:ideal}
With $r,\eps,A$ as in \cref{thm:fields}, for $d\le r$ outside a
proper closed subset one has
\begin{align*}
 h_{K_X}(x)+t h_{\mathfrak a}(x)-h_{\mathcal I^-_t(\mathfrak a)}(x)
    &\le d_K(x)+N^{(1)}_{K,S}(\mathfrak a,x)\\
    &\quad+\eps h_A(x)+\deg S+O(1).
\end{align*}
For $t=1$ this is the function field case of
\cite[Conjecture 4.2]{Ideal}.
\end{corollary}
\begin{proof}
We follow \cite[Proposition 4.3]{Ideal}. On a further resolution
$q:Y'\to Y$ principalize the pullback of $\mathcal I^-_t$ and write
$G$ for its divisor of zeros. The defining inclusion of ideals gives
$G\ge q^*(\lfloor(t-\delta)F\rfloor-J)$.
On each component of multiplicity $m>0$ in $F$ one has
$\lfloor(t-\delta)m\rfloor=\lceil tm\rceil-1$. Thus
\[
                   q^*(p^*K_X+tF)-G\le q^*(K_Y+F_{\red}).
\]
Apply \cref{thm:fields} on $Y$ with boundary $F_{\red}$ and
big line bundle $p^*A$. Outside the fixed excluded images the
effective difference contributes at least $-O(1)$ and the supports
agree away from finitely many base primes.
\end{proof}

There is also a gcd estimate without a contact term. Suppose the
ideal defines a nonempty subscheme of codimension at least two.
Every component of $F$ is exceptional and has positive coefficient
in $J$ by the Jacobian criterion. Put
\[
  c_{\mathfrak a}=
        \min_{F_j\subset\Supp F}
        \frac{\ord_{F_j} J}{\ord_{F_j} F}>0 ,
\]
where $F_j$ runs over the prime components. Since
$J\ge c_{\mathfrak a}F$, the empty-boundary inequality on $Y$ gives
\[
  h_{K_X}(x)+c_{\mathfrak a}h_{\mathfrak a}(x)
                   \le d_K(x)+\eps h_A(x)+O(1).
\]
For the ideal of a smooth centre of pure codimension $l$ its blowup
gives $c_{\mathfrak a}=l-1$. If $K_X$ is trivial and $x$ rational,
both the canonical and discriminant terms disappear up to $O(1)$.
This includes the gcd estimate of \cite{Gao} on abelian varieties.
For the blowup of a complex abelian variety at a point, Dolce and
Zucconi \cite{DZ} give an explicit linear genus error when the
projected image is a curve of geometric genus at least two.

\subsection{The two coefficients}

Both coefficients in \eqref{eq:vojta} are necessary already for a
constant three-pointed line over $k(t)$ with $k$ algebraically closed.
Use ordinary degree heights and $S=\varnothing$.
For $D=\{0,1,\infty\}$ the rational points $x=t^m$ have height $m$
and truncated count $m+2$. For the other coefficient take odd
$m\ge3$, let $C$ be the smooth model of
\[
                         v^2=1-t^m ,
\]
and take $x=v$ with $D=\{-1,1,\infty\}$. The degree over $k(t)$ is
two. The map $v$ has degree $m$ and the three fibres over $D$ have
one point each. The double cover by $t$ ramifies at the $m$ roots of
unity and at infinity. Hence
\[
           h_{K_{\PP^1}+D}(x)=m/2,\qquad
           N^{(1)}(D,x)=3/2,\qquad d_K(x)=(m+1)/2 .
\]
Each sequence avoids any fixed proper closed subset eventually.
Letting $\eps$ be arbitrarily small with $A=\OO(1)$ proves the
two claims.

The correction in \eqref{eq:defect} can itself be unbounded. On the
same covers take $x=v^3$ and $D=\{1,2,\infty\}$. The field of the point
is unchanged since $v=v^3/(1-t^m)$. At each root of unity, $v$ is
a parameter, $dt$ vanishes simply and $d(v^3)$ vanishes to order two.
The relative differential module over the product model of the line
therefore has length one there. These noncontacts alone subtract
$m/2$ from the normalized discriminant.

\section{Comparison with number field specialization}\label{sec:spec}

We record a scalar consequence of specialization. This argument uses OpenAI's relative number field
theorem \cite{Relative}. The proofs above are independent of that
theorem.

\begin{proposition}\label[proposition]{prop:spec}
The relative number field inequality of \cite{Relative} implies the
following assertion for fixed $(Y,E,H)$ as in \cref{thm:cot}.
Given $r,\eps$, outside a fixed proper closed subset of $Y$, every
map $x:C\to Y$ with a cover $\pi:C\to\PP^1$ of degree at most $r$
satisfies
\begin{equation}\label{eq:spec}
      \deg x^*(K_Y+E)\le \deg R_\pi+\#x^{-1}E+\eps\deg x^*H.
\end{equation}
Consequently it implies \cref{thm:vojta}.
\end{proposition}
\begin{proof}
First take the target data over a number field $K_0$. We use the
following feature of the relative theorem. There is one exceptional
set over $K_0$ such that for every number field $F\supset K_0$ and
every point $P$ outside that set over an extension $L/F$ of degree
at most $r$,
\[
 h_{K_Y+E}(P)\le N^{(1)}(E,P)+
 \frac{\sum_{w}(e_{w/F}-1)\log\mathrm N w}{[L:\mathbf Q]}
       +\eps h_H(P)+O_F(1).
\]
Here the sum is over finite places of $L$ and the heights are absolute
logarithmic heights. The relative theorem gives, for each fixed
$u>0$, a base error bounded by a constant times
$[F:\mathbf Q]^u(1+\log|\operatorname{Disc}F|/[F:\mathbf Q])$.
For this application only uniformity of the exceptional set in $F$
is needed.

Fix the curve and both maps over some such $F$, allowing this field
to depend on the diagram. Take $t\in\PP^1(F)$ of height tending to
infinity, avoiding the branch values and the images of the finitely
many points mapping into the exceptional set or the boundary.
Apply the displayed inequality at every closed point $P_j$ of the
fibre, evaluated by $x$, with $L_j=F(P_j)$. Multiply by $[L_j:F]$
and sum. Write $d=\deg\pi$. For any line bundle $M$ on $Y$ the
weighted sum of heights is
\[
        \sum_j [L_j:F]h_M(x(P_j))
             =(\deg x^*M)h(t)+o(h(t)).
\]
Indeed on $C$ the ratio of a height for $x^*M$ to the height for
$\pi^*\OO(1)$ tends to $\deg x^*M/d$. This follows by bounding with
rational multiples of $\pi^*\OO(1)$ on either side of that degree
ratio, using the lower bound for a positive-degree height.
The weighted sum of counts is at most
$(\deg T)h(t)+o(h(t))$ for $T=(x^*E)_{\red}$. Outside finitely many
fixed primes of $F$ an arithmetic contact is a reduction into $T$,
and the truncated count there is bounded by the height of $T$ up
to $O(1)$ by the local height formula. The omitted primes contribute
a bounded amount since $d\le r$.

Finally the weighted sum of the ramification terms is at most
$(\deg R_\pi)h(t)+O(1)$. To see this, spread $\pi$ as a finite flat
map away from finitely many primes of $F$. The discriminant divisor
of its trace pairing on the line is $\pi_*R_\pi$ on the generic
fibre, by the different formula in characteristic zero. After
shrinking the arithmetic base the same divisor identity holds for
the closures. At a good prime the fibre algebra is an order in
$\prod_j L_j$. Its discriminant is divisible by that of the maximal
order there, whose exponent is at least the sum of
$f_{w/v}(e_{w/v}-1)$ over the places in these fields. The discriminant
of the fibre order is obtained by evaluating the trace determinant
at $t$. Summing gives the asserted bound by the height of
$\pi_*R_\pi$. At the omitted primes the ramification sum using
$e_{w/v}-1$ is bounded in terms of $F,d$. Divide by $h(t)$ to
obtain \eqref{eq:spec}.

For an arbitrary algebraically closed field of characteristic zero,
descend the target to a finitely generated extension of a number
field. Spread the pair as a smooth projective family over a smooth
integral parameter variety over that number field, with relative
simple normal crossings boundary. After replacing $H$ by a power
and rescaling $\eps$, embed by $H$ over an open of the parameter
variety. Close the family in a product of projective spaces and
resolve the total pair preserving this open family. The pullback
of a product polarization is big and restricts to the chosen
polarization on the fibres. The argument just given applies on
this smooth total space with that big line bundle, since the
relative theorem permits a big error line. Its log canonical class
restricts to the fibre log canonical class. Its exceptional set
cuts a proper subset on the generic fibre. Any violation there
after extension of constants spreads to a finite-type family of
diagrams with the same degrees, contact count and avoidance of
containment in the exceptional set. Specialize at a closed point,
whose residue field is a number field. This contradicts
\eqref{eq:spec} over number fields.

For a fixed function field base curve $B$, compose $C\to B$ with
a fixed map $B\to\PP^1$ of degree $l$ after extending constants.
Use \eqref{eq:spec} with bound $rl$ on a smooth total model as in
\cref{sec:fields}. The extra ramification has degree
$(\deg\pi)(2g(B)-2+2l)$ by transitivity. After normalization it is
bounded for this $B$. The full-rank comparison on the generic fibre
follows by the log Jacobian, which gives an effective difference
$K_{\cY_K}+\cE_K-p^*(K_X+D)$, and \eqref{eq:comp} handles the big
height. Descend constants as before. This gives \cref{thm:vojta}.
\end{proof}

\paragraph{The role of uniformity.}
There is also a way to combine \eqref{eq:spec} with the transfer
argument in \cref{sec:planes,sec:cover}. Restrict the systems in
\cref{prop:generic} to $B_i$ of gonality at most a fixed $l$.
For each fixed target, \eqref{eq:spec} directly gives
\eqref{eq:generic} on these systems, since the extra term
$2g(B_i)-2+2l$ is $o(H_i)$. All changes of target in the proofs of
\cref{lem:fixed,lem:planes} preserve the base curves. Thus the same
argument proves \cref{thm:cot} with constants and exceptional set
allowed to depend also on $l$. This suffices even for
\cref{thm:fields} on each fixed polarized base, since the slices
in \cref{sec:fields} have fixed genus $g$ and hence gonality at most
$g+1$ by Riemann--Roch.

For arbitrary $B$, the bound $rl$ in the specialization argument
grows with the gonality. In \cref{thm:cot} we have only to fix the
target data, $r$ and $\eps$. The input giving this uniformity is
\cref{prop:generic} for unrestricted $B_i$. In fact the proof shows
that the scalar case $\pi=\mathrm{id}$ of \eqref{eq:geo} for all
smooth projective pairs implies the full \cref{thm:cot}. It gives
\eqref{eq:generic} by division by $H_i$ and passage to arbitrarily
small ample errors, after which the transfer applies unchanged.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus 1pt minus 1pt}
\raggedright

\bibitem{Abe}
T. Abe, \emph{Lang--Vojta conjecture over function fields for very
general log projective spaces}, \arx{2606.14074}.

\bibitem{ADK}
D. Abramovich, J. Denef and K. Karu,
\emph{Weak toroidalization over non-closed fields},
\arx{1010.6171}.

\bibitem{ACG}
P. Autissier, A. Chambert-Loir and C. Gasbarri,
\emph{On the canonical degrees of curves in varieties of general type},
Geom. Funct. Anal. \textbf{22} (2012), 1051--1061,
\arx{1003.3804}.

\bibitem{CP}
F. Campana and M. P\u{a}un,
\emph{Foliations with positive slopes and birational stability of
orbifold cotangent bundles}, \arx{1508.02456}.

\bibitem{CT}
L. Capuano and A. Turchet, \emph{Lang--Vojta conjecture over function
fields for surfaces dominating $\mathbf G_m^2$}, \arx{1911.07562}.

\bibitem{DZ}
P. Dolce and F. Zucconi, \emph{Uniform bounds for singularities
of curves in abelian varieties}, \arx{2612.13526}.

\bibitem{Gao}
G. Gao, \emph{GCD and ABC inequalities for abelian varieties over
function fields}, \arx{2610.20379}.

\bibitem{GF}
N. Garcia-Fritz, \emph{On the conjectures of Vojta and Campana over
function fields with explicit exceptional sets}, \arx{2203.00626}.

\bibitem{Gasbarri}
C. Gasbarri, \emph{The strong $ABC$ conjecture over function fields
(after McQuillan and Yamanoi)}, \arx{0811.3153}.

\bibitem{GKP}
D. Greb, S. Kebekus and T. Peternell,
\emph{Movable curves and semistable sheaves},
Int. Math. Res. Not. IMRN (2016), no.~2, 536--570,
\arx{1408.4308}.

\bibitem{GNSW}
J. Guo, K. D. Nguyen, C.-L. Sun and J. T.-Y. Wang,
\emph{Vojta's abc conjecture for algebraic tori and applications
over function fields}, \arx{2106.15881}.

\bibitem{ABC}
OpenAI, \emph{The abc conjecture},
\oai{The-abc-conjecture}, December 11, 2026.

\bibitem{BL}
OpenAI, \emph{Vojta's conjecture and strong Bombieri--Lang},
\oai{Vojtas-conjecture-and-strong-Bombieri-Lang}, December 11, 2026.

\bibitem{Relative}
OpenAI, \emph{Relative truncated height inequality},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Vojta/Unbounded/RelativeTruncatedHeight.lean}{theorem}
and \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/ComparatorChallenges/UnboundedVojta.lean}{definitions},
OpenAI Math Release, December 12, 2026.

\bibitem{Vojta}
P. Vojta, \emph{A more general abc conjecture}, \arx{math/9806171}.

\bibitem{VojtaSplit}
P. Vojta, \emph{On the abc conjecture and diophantine approximation by
rational points}, \arx{math/9908024}.

\bibitem{Ideal}
P. Vojta, \emph{Multiplier ideal sheaves, Nevanlinna theory, and
Diophantine approximation}, \arx{0709.3322}.

\bibitem{WP}
P. Wu and Q. Peng, \emph{High-dimensional orbifold Campana--Vojta
inequalities, strong orbifold Bombieri--Lang, and exact computability
of the intrinsic exceptional locus},
\href{https://doi.org/10.5281/zenodo.25154105}{Zenodo, version 1.1.0},
December 13, 2026.

\bibitem{Yamanoi}
K. Yamanoi, \emph{Holomorphic curves in algebraic varieties of
maximal Albanese dimension}, Internat. J. Math. \textbf{26} (2015),
no.~6, 1541006, \href{https://drive.google.com/open?id=1CA3FVdxFrjr3IX4EfzamOG3OUKyJZ3r-}{author's version}.

\bibitem{Yasuda}
T. Yasuda, \emph{Vojta's conjecture for singular varieties},
\arx{1610.03593}.

\end{thebibliography}
\endgroup
\end{document}